\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\cX}{\mathcal X}
\newcommand{\cC}{\mathcal C}

\newcommand{\cL}{\mathcal L}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\push}{_{\#}}
\newcommand{\tensor}[1]{^{\otimes #1}}

\newcommand{\fint}{\operatorname{Avg}}
\title[The Kraichnan saturation transition]{The saturation transition for passive scalar exponents in the incompressible Kraichnan model}
\date{December 29, 2026}
\hypersetup{pdftitle={The saturation transition for passive scalar exponents in the incompressible Kraichnan model}}
\makeatletter
\@ifclassloaded{amsart}{%
  \author{Ian D'Ambrosio}
  \let\nth@setauthors\@setauthors
  \def\@setauthors{\nth@setauthors
    {\par\nobreak\smallskip\centering\normalfont\small Nth Research Collective\par}}
}{%
  \author{Ian D'Ambrosio\\ Nth Research Collective}
}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdfauthor={Ian D'Ambrosio}}}{}}
\makeatother
\begin{document}
\begin{abstract}
Fix the dimension $d\ge2$. As the even order tends to infinity, the
structure function exponents have a finite limit exactly when the velocity
covariance exponent $\xi$ exceeds one. At and below one they diverge.
The bounded range agrees with the range of Chertkov's saturation
prediction (1997). We obtain pure
powers at each fixed even order, with strictly increasing, strictly
concave exponents. The proof follows the difference of two particle
distributions through successive changes of scale.
\end{abstract}
\maketitle

\section{The transition}
Saturation means that the exponents ``tend to a constant at large $N$''
\cite[Sec.~III.D]{FGV}. It does not require equality at two finite orders.
Balkovsky and Lebedev \cite[abstract]{BL} predict exponents that are
``$n$ independent'' above a critical order. For $0<\xi\le1$ even the
finite limit fails at fixed dimension. The order of limits matters:
we take molecular diffusivity to zero at fixed separation, then separation
to zero at fixed order, and only then let the order grow.

Consider $\partial_t\theta+u\cdot\nabla\theta=\kappa\Delta\theta+f$
on $\R^d$ in the particle convention of Sections~\ref{particles}
and~\ref{station}. The independent centered Gaussian fields $u,f$ are
white in time. We use relative coordinates for the velocity, with
stationary increments of covariance rate $2D(z)$ at separation $z$:
\begin{equation}\label{D}
 D(z)=|z|^\xi\big((d-1+\xi)I-\xi\widehat z\widehat z^{\,T}\big),
 \qquad D(0)=0,\quad \widehat z=z/|z|\quad(z\ne0).
\end{equation}
Let $d\ge2$, $0<\xi<2$ and $\gamma=2-\xi$. The source has covariance
rate $\chi(z/L)$, where $L>0$. Assume that $\chi$ is real, continuous,
positive definite and not identically zero, with
$|\chi(z)|\le C(1+|z|)^{-d-\epsilon}$ for some $\epsilon>0$.
We allow anisotropy and changes of sign.

We use the stationary law obtained by transporting the source from
the infinite past with no initial scalar. At a fixed observation time,
each source increment contributes its average against the backward
particle distribution from the observation point. At zero diffusivity
we use the limit from positive diffusivity. Two particles started
together then have distinct positions at every positive elapsed time.
Write $S_n(re;L)=\E|\theta(re)-\theta(0)|^n$, $|e|=1$.
\begin{thm}\label{main}
For every positive even $n$, uniformly in $e$ as $r/L\downarrow0$,
\begin{equation}\label{ans}
 S_n(re;L)\sim C_n(\chi)L^{n\gamma/2}(r/L)^{\zeta_n},
 \qquad 0<C_n(\chi)<\infty.
\end{equation}
The exponents depend only on $d,\xi,n$. With $\zeta_0=0$,
\[
 \zeta_2=\gamma,\qquad
 0<\zeta_{n+2}-\zeta_n<\zeta_n-\zeta_{n-2}\quad(n=2,4,\ldots).
\]
In particular $\zeta_n<n\gamma/2$ for $n>2$. Moreover,
\begin{equation}\label{transition}
 \lim_{p\to\infty}\zeta_{2p}
 \begin{cases}
 =+\infty & 0<\xi\le1,\\
 <+\infty & 1<\xi<2.
 \end{cases}
\end{equation}
\end{thm}

\subsection{What survives one change of scale?}
Start two particles at $re$ and $0$. Given the common random transport,
let $A$ and $B$ be their backward position distributions at time $t$.
The increment tests the signed measure $A-B$. For example, if
$A=(\delta_x+\delta_y)/2$ and $B=(\delta_y+\delta_z)/2$ with distinct
points, the common atom cancels. The total variation drops from two
to one. A further common probability kernel cannot undo this loss.
At order $n$ a factor $1/2$ in the signed input costs $2^{-n}$.

The question is therefore whether the two distributions can avoid
\emph{all} loss. For $\xi>1$ we keep them in separate balls through a
doubling of scale. The probability bound must hold for arbitrarily many
particles at once. For $\xi\le1$ we prove that the two distributions
have the same null sets after any positive time. This gives strict loss.
To turn it into divergence we also control particles that start far away.

Why does the answer change at $\xi=1$? From one starting point, sample
two endpoints independently given the velocity over a time $h$.
Keep the one farther along a fixed direction. Write $a$ for the mean
advance at $h=1$. It is positive by the maximum identity after
\eqref{disp}. Scaling gives mean advance per unit time $a h^{1/\gamma-1}$.
For $\xi<1$ this grows without bound as $h$ decreases. At $\xi=1$
shorter steps no longer help. Lemma~\ref{speedgain} instead increases
the number of choices to obtain arbitrarily large speeds.
The choice preserves conditional null sets because the tree is finite.

For $\xi>1$ the same two-choice speed tends to zero. This alone does
not rule out faster selection. Instead, when we halve the smoothing
scale on a time interval of length $h$, \eqref{fd} bounds the difference
between the two flow maps at each starting point
in $L^p$ by $C_p h^{1+(\xi-1)/2}$. Even after summing over $1/h$ intervals,
a positive power of $h$ remains. Lemma~\ref{common} retains a positive
power uniformly over starting points and sums over dyadic scales.

\subsection{Proof of Theorem~\ref{main}: outline}
Sections~\ref{particles} and~\ref{smooth} construct the transition and
rescale it to a compact operator. Proposition~\ref{pf} isolates one
decay rate at each even order. Positivity here concerns powers of
signed measures, not pointwise signs of their densities.
Section~\ref{strict} proves strict concavity. This gives the integrability
needed in Section~\ref{station} to transfer the rates to stationary
increments above order two. A separate cancellation treats order two.
In Section~\ref{reach}, Proposition~\ref{ac} gives the overlap needed
for divergence. In Section~\ref{sep}, Proposition~\ref{trap} gives
separation at a cost independent of order, hence bounded exponents.

\subsection{Predictions and simulations}
Kraichnan studied how strain fluctuations affect the scalar spectrum
\cite{K68} and later addressed anomalous scaling of scalar increments
\cite{K94}. His prediction of unbounded growth with order differs from
our bounded branch for $1<\xi<2$.
We use $\gamma=2-\xi$ to describe the ranges of two saturation predictions.
See Chertkov \cite[Eq.~(3)]{Ch} and Balkovsky and Lebedev
\cite[Eqs.~(6) and (9)]{BL}. Chertkov studies $2n$ particles for $n\gg d$.
He predicts saturation for $0<\gamma<1$ and explains why his calculation
does not apply for $1<\gamma<2$. Balkovsky and Lebedev use a saddle
point for $n\gg1$ and $d\gamma\gg1$. They predict
\[
 \zeta_n=\gamma n_c/4 \qquad (n>n_c),\qquad n_c=d\gamma/[2(2-\gamma)].
\]
At every fixed $d$, strict increase excludes an exact plateau.
For $\xi\le1$ even a finite limiting value is impossible, however
large the fixed dimension. Thus the displayed prediction cannot have
bounded absolute error as $n\to\infty$ in that range at fixed $d$.
We do not estimate the error when $d$ and $n$ grow together.

Celani, Lanotte, Mazzino and Vergassola \cite[arXiv v1, Fig.~8]{CLMV} report
numerical evidence for saturation in the three-dimensional Kraichnan model.
The velocity has H\"older
exponent $(2-\gamma)/2$. In two dimensions they use a Navier--Stokes
flow instead.

In their review, Falkovich, Gaw\k{e}dzki and Vergassola \cite[Sec.~III.D]{FGV}
report that the fourth and sixth exponents agree with each other within errors at
$\gamma=0.125$ ($\xi=1.875$). This example lies on the bounded side
of \eqref{transition}. The authors note that the error bars preclude
a rigorous conclusion from the data alone. They conclude that the data
together with the instanton argument leave little doubt about saturation
in the Kraichnan model. They expect saturation for orders
$N\gg (2-\xi)d/\xi$ \cite{FGV}. At fixed $d$, \eqref{transition}
contradicts this expectation for $0<\xi\le1$.

\subsection{Relation to earlier results}
The multiparticle approach and its connection with anomalous scaling
go back to work including \cite{GK,BGK,BGK2}. Bernard, Gaw\k{e}dzki
and Kupiainen study slow modes and the separation of initially coincident
particles. Hakulinen \cite{Hak} studies the degenerate elliptic operators
that govern the correlations. Le Jan and Raimond \cite{LJR} explain how
compatible motions of finitely many points give random transition kernels.
We construct the kernels directly. We need composition in law on independent
time intervals, not a simultaneous flow identity for all starting points.

For the decaying scalar on a torus, Rubtsov claims power equivalents
for averaged increments throughout $0<\xi<2$. The first result covers
orders $p>1$ and gives concavity \cite[Theorem~1.1 and Corollary~1.3]{RubForced}.
The second covers $p>0$ and gives strict concavity
\cite[Theorem~2.1]{RubDecay}. For stationary forcing on the torus,
Rubtsov claims a one-sided bound for $p>2$ throughout this range
of $\xi$ \cite[Theorem~1.6]{RubAnomaly}. This bound gives strict
anomalous scaling if the exponents exist. For the forced scalar in
the whole space, Rubtsov claims a power law for the spherical average
of the structure function \cite[Theorem~1.7]{RubForced}. This requires
small $\xi$, with a threshold that depends on the order.
Here we obtain directional equivalents in the forced whole space for
every even order at fixed $\xi$ and locate the transition at $\xi=1$.

Chen \cite[Theorem~3(3)]{PC} claims boundedness for every $d\ge2$
and $0<\xi<2$. This includes our bounded branch but contradicts
\eqref{transition} for $0<\xi\le1$. Section~\ref{reach} uses divergence
to show why the proposed increment bound cannot hold
uniformly in the order for our stationary law at $d=2$, $\xi=1$.

\section{Relative particles and the entrance law}\label{particles}
At a collision the zero-diffusivity equation alone does not specify
how to separate the labels. We first determine the entrance for a pair.
A comparison of characteristic functions then transfers pair continuity
to any number of labels, including simultaneous collisions.

\subsection{Noise and ellipticity}
Subtract the position of a reference particle labelled $0$ from each
of $m$ positions. Call the resulting coordinates $x_1,\ldots,x_m$.
We use the standard symmetric cross covariance for velocity increments.
With this convention polarization gives the generator
\begin{equation}\label{gen}
 \cL_m=\tfrac12\sum_{i,j=1}^m
 [D(x_i)+D(x_j)-D(x_i-x_j)]:\nabla_i\nabla_j .
\end{equation}
Here the colon contracts both matrix indices. At diffusivity $\kappa$
add $2\kappa(\delta_{ij}+1)I$ inside the brackets. The common term
comes from the independent molecular motion of the reference particle.
Write $P_t^{(m)}$ for the transition on functions, with a subscript
$\kappa$ when needed.

Let $H=L^2(\R^d,\dd k;\R^d\oplus\R^d)$ and let $\Pi_k$ project onto
$k^\perp$. Define $\sigma(x):H\to\R^d$ by integration against the two
matrix kernels
\[
 c|k|^{-(d+\xi)/2}\Pi_k\big(\cos(k\cdot x)-1,\ \sin(k\cdot x)\big).
\]
The squared norm at zero frequency is locally integrable since
$\int_0^1 r^{1-\xi}\dd r<\infty$. At infinity use $\xi>0$.
The product $\sigma(x)\sigma(y)^*$ equals $F(x)+F(y)-F(x-y)$, where
\[
 F(z)=c^2\int (1-\cos(k\cdot z))|k|^{-d-\xi}\Pi_k\dd k.
\]
By rotation and scaling, $F(z)=|z|^\xi(AI+B\widehat z\widehat z^T)$.
Its divergence vanishes distributionally by frequency truncation and
$\Pi_k k=0$. Hence $\xi A+(d-1+\xi)B=0$. The transverse quadratic
form is positive, so we can choose $c>0$ to give $F=D$.

For a smooth compactly supported divergence-free field $v$, Fourier
inversion gives $\sigma(x)h=v(x)-v(0)$. Indeed divide the cosine and
sine coefficients by the scalar multiplier. Transversality leaves them
unchanged under $\Pi_k$, and
\[
 \|h\|_H^2=C\int |k|^{d+\xi}|\widehat v(k)|^2\dd k<\infty.
\]
Take $x_0=0$ and let $r_i=\min_{j\ne i}|x_i-x_j|>0$ for $i\ge1$.
For any unit vector $w$ we can arrange $v=w$ near $x_i$ with support
in $B(x_i,r_i/2)$. In coordinates $z=x-x_i$, take the row divergence
of $(w_a z_b-w_b z_a)/(d-1)$ times a smooth cutoff equal to one near
zero. Antisymmetry gives zero divergence of the field. Scaling a fixed
cutoff gives $\|h\|_H^2\le C r_i^{-\xi}$.
Test against $w=p_i/|p_i|$ for each nonzero $p_i$, then sum the
Cauchy--Schwarz bounds to obtain
\begin{equation}\label{ell}
 \left\|\sum_i\sigma(x_i)^*p_i\right\|_H^2
 \ge c_m\sum_i r_i^\xi |p_i|^2.
\end{equation}

Off the diagonals the covariance thus has a smooth positive square root.
The locally Lipschitz stochastic equation gives uniqueness up to collision
or explosion. For any pair the difference has generator $D(z):\nabla^2$.
On radial functions it acts as
$(d-1)r^\xi(\partial_{rr}+(d-1+\xi)r^{-1}\partial_r)$.
For $u=r^\gamma$ this becomes
\begin{equation}\label{bes}
 au\partial_{uu}+b\partial_u,\qquad
 a=(d-1)\gamma^2,\quad b=(d-1)d\gamma,\quad b/a=d/\gamma>1.
\end{equation}
The positive harmonic function $u^{1-b/a}$ diverges at zero. Stopping
between two radii shows that the probability of hitting the inner one
before the outer one tends to zero as the inner radius decreases to zero.
This excludes all pair collisions from distinct starts.

For clarity, on bounded time intervals and compact starting sets we have
\[
 \E\sup_{s\le T}|X_s|^{2p}\le C_{p,T},\qquad
 \E|X_t-X_s|^{2p}\le C_{p,T}|t-s|^p
\]
for integers $p\ge1$, uniformly for $0\le\kappa\le1$.
Indeed the trace of the covariance is bounded by $C(1+|X|^2)$.
The martingale maximal moment inequality up to a ball exit bounds the
first left side by a constant plus its time integral times a constant.
Gronwall's inequality and increasing the ball give nonexplosion and
the first estimate. The same martingale inequality on $[s,t]$ gives
the second. These bounds also give tightness on continuous path space.

\subsection{Positive molecular diffusivity}
We give the uniqueness argument because we need convergence from
arbitrary moving starts. When $\kappa>0$ the covariance is uniformly
positive. On each ball it is H\"older of exponent $\eta=\min(1,\xi)$,
by homogeneity near zero and the derivative bound away from zero.
Blend the matrix outside the ball with the identity to get a bounded
uniformly positive H\"older matrix $A$. Smooth approximations preserve
the ellipticity bounds. Tightness and passage in the martingale identities
for compact smooth tests give existence for $A$.

Write $g_t(x,y)$ for the Gaussian density at $y$ with mean $x$ and
covariance $tA(y)$, freezing the matrix before evaluating the density.
Let $G_t,H_t$ act by integration in $y$ with kernels
\[
 g_t(x,y),\qquad \tfrac12(A(x)-A(y)):\nabla_x^2 g_t(x,y).
\]
In dimension $M=md$ the Hessian is bounded by
$Ct^{-1-M/2}\exp(-c|x-y|^2/t)$ by Gaussian differentiation. Thus
$\|H_t\|_{\infty\to\infty}\le Ct^{-1+\eta/2}$.
For bounded continuous $f$, substitution $y=x+\sqrt t\,z$ and Gaussian
domination give $G_t f\to f$ locally uniformly and a uniform norm bound.
Apply It\^o's formula to $G_{t-s}f(X_s)$ up to $t-\delta$. Letting
$\delta\downarrow0$ gives
\[
 \E_x f(X_t)=G_t f(x)+\int_0^t\E_x H_{t-s}f(X_s)\dd s.
\]
For two solutions from $x$, take the supremum of the difference of
expectations over continuous $|f|\le1$ and $t\le T$. Since $H_u f$
is continuous for $u>0$, this supremum is at most itself times
$2CT^{\eta/2}/\eta$. Choose $T$ to make the factor less than one.
Conditioning at deterministic times gives the same identity from the
new start. Iteration determines all finite-dimensional laws.
Uniqueness localizes: continue a stopped solution from its exit point
using the unique blended law. This law depends measurably on the start
by tightness and uniqueness. Increasing the balls now gives global
uniqueness by the moment estimates. The same tightness argument gives
weak continuity in the start.

\subsection{Extension across collisions}\label{entrance}
Write $Z$ for a pair difference and $U=|Z|^\gamma$. For $U_0=u>0$
and $\kappa=0$, \eqref{bes} gives
\begin{equation}\label{lap}
 \E_u e^{-\lambda U_t}=(1+at\lambda)^{-b/a}
 \exp\left(-\frac{u\lambda}{1+at\lambda}\right),\qquad \lambda\ge0.
\end{equation}
Indeed the right side solves the backward equation by differentiation.
Evaluating at remaining time and current position gives a bounded
martingale. At $u\downarrow0$ the law tends to a gamma law with shape
$b/a$ and scale $at$.

In polar coordinates the angular term is
$(d-1+\xi)U^{-1}\Delta_{\mathbb S^{d-1}}$ with no mixed derivatives.
Thus an independent spherical Brownian motion with generator
$\Delta_{\mathbb S^{d-1}}$, run at time $(d-1+\xi)I_t$ with
$I_t=\int_0^t U_s^{-1}\dd s$, realizes the angle by off-zero uniqueness.
It\^o's formula gives
\[
 \log(U_t/u)=(b-a)I_t+M_t,\qquad [M]_t=2aI_t.
\]
For any fixed $R$, stopping when $I$ reaches $R$ bounds the stopped
martingale's second moment by $2aR$. The left side tends to infinity
in probability by \eqref{lap}. Hence $\PP(I_t\le R)\to0$.
These arguments also hold along times tending to any $t>0$.

Conditional on the radial path, a spherical harmonic of degree $l>0$
has mean equal to its initial value times
$\exp[-l(l+d-2)(d-1+\xi)I_t]$. This follows by applying the angular
generator to the harmonic. The factor tends to zero in mean.
Finite sums of spherical harmonics contain the restrictions of polynomials
and are uniformly dense among continuous functions on the sphere.
Testing also against bounded continuous functions of the radius proves
that the limiting angle is uniform and independent of the radius.
This specifies the continuous pair entrance.

We next check that molecular motion selects this entrance. At positive
$\kappa$ the radial generator gains $2\kappa(\partial_{rr}+(d-1)r^{-1}\partial_r)$.
A radial harmonic function has derivative
\[
 \frac{1}{r^{d-1}((d-1)r^\xi+2\kappa)}.
\]
Its integral diverges at zero even for $d=2$. Stopping as above excludes
hits of zero from outside. The drift of $U$ is now
$b+2\kappa\gamma(d+\gamma-2)r^{\gamma-2}\ge b$.
For a start inside the ball of radius $\delta$, its first exit time
$\tau_\delta$ therefore satisfies
$\E\tau_\delta\le\delta^\gamma/b$. First stop also at an inner radius
and a bounded time, then remove both restrictions. At the origin the
same estimate follows by weak path continuity and lower semicontinuity
of the exit time from an open ball.

Suppose $\kappa\downarrow0$ and $Z_0\to0$. Fix $0<\rho<t/2$.
The probability of exit after $\rho$ is at most $\delta^\gamma/(b\rho)$.
On earlier exits restart on the sphere by conditioning the martingale
problem at exit and using uniqueness. For fixed $\delta$, convergence
to the zero-diffusivity law is uniform there for remaining times in
$[t-\rho,t]$, against each bounded continuous test. Indeed path tightness
and passage in the generator identity give that law along every converging
sequence of starting points and times, by off-zero uniqueness.
Now send $\delta$ to zero and then $\rho$ to zero. Pair continuity gives
the asserted limit, also for observation times tending to $t$.

\subsubsection*{From pairs to arbitrary lists}
Let $\psi_t(k,z)=\E_z\exp(ik\cdot Z_t)$, with diffusivity implicit.
Let $F(x)$ be the joint characteristic function at fixed frequencies
for starts $x$. Change only one position from $v$ to $w$, with frequency
$k$ at that label. Denote the resulting starts by $x,x'$. Then
\begin{equation}\label{char}
 |F(x)-F(x')|^2\le 2\operatorname{Re}\big(\psi_t(k,0)-\psi_t(k,v-w)\big).
\end{equation}
At zero diffusivity we prove this first when both lists have distinct
positions including the reference. Run $N$ distinct labels close to $v$
and $N$ close to $w$ together with the unchanged labels. Choose all
positions distinct. Replace each of the two phases by the average of
its $N$ copies. Deleting labels preserves the prescribed transition by
\eqref{gen} and uniqueness. Hence the difference of expectations tends
to $F(x)-F(x')$ as the neighborhoods shrink.

The unchanged phase has modulus one. Cauchy--Schwarz bounds the squared
difference by the expected squared modulus of the difference of averages.
The diagonal terms in this last expression contribute $2/N$. For distinct
labels the common reference cancels, so pair continuity gives the limit
\[
 2/N+2(1-1/N)\operatorname{Re}\psi_t(k,0)
 -2\operatorname{Re}\psi_t(k,v-w).
\]
Send $N$ to infinity. This proves \eqref{char}. The same argument works
at positive diffusivity even for repeated starts. The distinction between
one label counted twice and two labels at one point is essential.

For two lists approaching the same configuration, change one label at
a time through a third nearby list disjoint from both and the reference.
By \eqref{char} the differences tend to zero. Tightness and uniqueness
of characteristic functions give a unique weak extension. For vanishing
diffusivity compare first to a fixed nearby distinct list, where convergence
follows from off-diagonal uniqueness. Then shrink its distance to the
target. The pair limit just proved makes the comparison error tend to zero.
This also proves joint continuity at positive times. At time zero use
the increment estimates.

The extended transitions compose by passage to the limit in the
semigroup identity, since they preserve bounded continuous functions.
Projection and a change of reference pass to the limit too. For the
latter, subtract the new reference coordinate from all positions in
\eqref{gen}. All single-coordinate covariance terms cancel in differences.
At zero diffusivity, space dilation by $R$ corresponds to time dilation
by $R^\gamma$ by homogeneity. These identities hold at collisions by
continuity. The extended laws give continuous processes by path tightness
and convergence of finite-dimensional laws. At any positive time every
pair is distinct almost surely by \eqref{lap}. Restarting at positive
rational times excludes collisions at all later times.

\subsection{Random kernels}\label{kernels}
For each $t>0$ we construct a jointly measurable random probability
kernel $K_t$ such that, including repetitions,
\begin{equation}\label{mom}
 \E\bigotimes_{i=1}^m K_t(x_i,\dd y_i)=P_t^{(m)}(x,\dd y).
\end{equation}
Write $\mu K_t=\int K_t(x,\cdot)\mu(\dd x)$. The construction applies
also at positive diffusivity.

For finitely many starts take $N$ labels at each start and form their
empirical endpoint probabilities. These random probabilities are tight.
Indeed choose closed balls with expected outside masses at most $\epsilon 2^{-2j}$
for $j\ge1$, using the one-point laws. Except with probability at most
$\epsilon$ per start, all outside masses are at most $2^{-j}$.
These constraints define a weakly compact set by tightness and closedness.
In a product of $m$ empirical integrals the fraction of terms reusing a
label is at most $m(m-1)/(2N)$. All other terms give the required moment
by projection. Thus every weak limit satisfies \eqref{mom}. These moments
determine the law, since bounded tests have determinate joint moments
on compact boxes and a countable family of tests determines a probability.

Consistency gives simultaneous rows on a countable dense set. As two
starts approach each other on a compact set, each bounded continuous
test of their rows differs by a quantity tending to zero in mean square,
by the two-label identity. Tightness therefore places any joint limit
on the diagonal. In a bounded complete metric for weak convergence the
expected row distance tends uniformly to zero there. Round each input
measurably to dense points with errors decreasing to zero. Choose the
meshes so that consecutive expected distances on the ball of radius $j$
are at most $2^{-j}$. The pointwise limit exists almost surely for each
fixed input. Assign $\delta_0$ wherever it fails. This defines a jointly
measurable kernel with the desired moments by continuity.

For independent successive kernels, Fubini and \eqref{mom} give the
moments of the composite by transition composition. An exceptional set
of inputs need not be empty for a given environment. It has zero mass
almost surely under any independent input probability, by integrating
the fixed-input failure probabilities. We use no such assertion for
an input chosen from the same environment.

\subsubsection*{Continuity in mean total variation}
Return to $\kappa=0$. Write $q_t(z)$ for the pair density at zero from
$z$, evaluated by radial mollification. Expanding \eqref{lap} gives a
mixture of gamma laws of scale $at$ and shapes $d/\gamma+j$, with
$j$ Poisson of mean $|z|^\gamma/(at)$. Indeed rewrite the exponent as
$-u/(at)+u/[at(1+at\lambda)]$. Changing from $U$ to polar volume gives
a factor $r^{\gamma j}$ in each term. The series converges uniformly
near zero by the factorial denominator. Only $j=0$ contributes there:
\[
 q_t(z)=c_{d,\xi}t^{-d/\gamma}\exp(-|z|^\gamma/(at)).
\]
Convolve two rows with smooth compact radial probability mollifiers.
By \eqref{mom} the expected inner product tests the pair difference
against the convolution of the mollifiers. It tends to $q_t(x-y)$
as both radii shrink independently. Taking $x=y$ gives a Cauchy family
in $L^2(\Omega\times\R^d)$. Testing against compact continuous functions
identifies the limit as the row density. Hence
\begin{equation}\label{l2}
 \E\|K_t(x)-K_t(y)\|_2^2=2(q_t(0)-q_t(x-y)).
\end{equation}
Use Cauchy--Schwarz on a ball and one-point tails outside it. This
gives continuity in expected total variation, uniformly for starts in
compact sets and times in compact subintervals of $(0,\infty)$.

\section{Smoothing and the scale semigroup}\label{smooth}
From now on take $\kappa=0$ unless stated otherwise. We need two
different smoothing properties. Continuity of the rows gives compactness
after rescaling. A bound on the density will also let us test several
coordinates at the same point.

Set $N=md$, $V(z)=(1+|z|^2)^{\gamma/2}$ and
$W_c(x)=\exp(c\max_{1\le i\le m}V(x_i))$. Write $L^1(W_c)$ for
the space with norm $\int |g|W_c\dd x$. For measures use
$\|\nu\|_{W_c}=\int W_c\dd|\nu|$.

\begin{lem}\label{heat}
For $t>0$ the transition $P_t^{(m)}$ has a density $p_t(x,y)$,
symmetric almost everywhere. It is continuous in $x$ as an $L^1$ row
and bounded by $C_m t^{-N/\gamma}$. For fixed $t,c>0$ there exists
$c'>0$ such that for every $x$ and almost every $y$,
\begin{equation}\label{tail}
 p_t(x,y)\le C W_c(x)/W_{c'}(y).
\end{equation}
\end{lem}

\begin{proof}
The product in \eqref{mom} has a density almost surely for each fixed
list by \eqref{l2}. Telescoping that product gives
\[
 \|P_t^{(m)}(x,\cdot)-P_t^{(m)}(x',\cdot)\|_{\TV}
 \le\sum_i\E\|K_t(x_i)-K_t(x_i')\|_{\TV}.
\]
Thus row continuity holds even at a multiple collision.

We prove the density bound by approximation on a periodic box
$[-R,R]^N$, with ordinary volume. Write $a$ for the joint covariance
in \eqref{gen}. Choose a smooth cutoff $0\le u_R\le1$ supported in the
open box away from all collisions, including those with the reference.
Take it equal to one on $[-R/2,R/2]^N$ where all distances exceed $2/R$.
Set
\[
 a_R=u_R a+(1-u_R)R^\xi I,\qquad
 L_R=\tfrac12\nabla\cdot(a_R\nabla).
\]
Since $r_i\le\sqrt d R$, the lower bound \eqref{ell} holds for $a_R$
with a constant independent of $R$. Where the cutoff is identically one,
incompressibility gives $L_R$ equal to the original generator.

Use the diffusion with noise $a_R^{1/2}$ and drift
$\tfrac12\operatorname{div}a_R$. Both are smooth and periodic since
$a_R$ is strictly positive. Its transition $U_t$ takes smooth data to
$C^2$ by differentiation in the start, as detailed below for smooth
flows. It\^o's formula applied to $U_hU_t f$ at $h=0$ gives
$\partial_t U_t f=L_R U_t f$ (the derivative also exists by applying
the formula to $U_tU_h f$). Integration by parts makes
$\langle U_s f,U_{t-s}g\rangle$ constant in $s$. Thus $U_t$ is symmetric
and contracts $L^1$ since it preserves constants. For $g=U_t f$ we get
\[
 \frac{\dd}{\dd t}\|g\|_2^2=-2\mathcal E(g,g),\qquad
 \mathcal E(g,g)=\tfrac12\int \nabla g\cdot a_R\nabla g\,\dd x.
\]

Choose $2d/(d+2)<p<2d/(d+\xi)$ and put $q=\xi p/(2-p)<d$.
Fix all but coordinate $i$. On a $d$-cube $Q$ of side $\ell$ write
$\fint_Q$ for the average. The average of $r_i^{-q}$ is at most
$C_m\ell^{-q}$: bound the maximum by the sum over the other points.
For each point within distance $\ell$ of $Q$, integrate over the ball
of radius $(1+\sqrt d)\ell$ about it. For farther points use the
pointwise bound. We claim
\[
 \fint_Q |g-g_Q|^2
 \le C\ell^2\left(\fint_Q|\nabla_i g|^p\right)^{2/p}
 \le C_m\ell^\gamma\fint_Q r_i^\xi|\nabla_i g|^2.
\]
Here $g_Q$ is the coordinate average. To see the first inequality,
replace $g$ by its averages on successive dyadic subdivisions of $Q$.
On each parent of side $s$ the change on a child is at most
$C_d s$ times the parent average of $|\nabla_i g|$. Indeed, average
the difference of two values along coordinate segments between two
independent uniform points of the parent, then restrict one point to
the child at cost $2^d$. Thus the unnormalized $L^2$ norm of the change
on the parent is at most $C_d s^{1+d/2-d/p}$ times the local $L^p$
norm of the gradient. Sum in $\ell^2$ over parents using $p<2$.
The powers of $s$ sum geometrically since $1+d/2-d/p>0$, and the averages
converge uniformly. The second inequality follows by H\"older with the
bound on $r_i^{-q}$.

On a product cube average one coordinate at a time. The successive
changes are orthogonal. Each earlier average contracts $L^2$ and commutes
with the next projection. Sum over a tiling and use
\eqref{ell}. The squared norms of the full averages sum to at most
$\ell^{-N}\|g\|_1^2$. Hence
\[
 \|g\|_2^2\le C\ell^\gamma\mathcal E(g,g)+C\ell^{-N}\|g\|_1^2.
\]
For $Y=\|g\|_2^2>0$ put $b^N=2C\|f\|_1^2/Y$. If $b\le 2R$, take
the smallest dyadic subdivision length $\ell\ge b$ of the box.
Then $\ell<2b$ and $Y'\le-cY^{1+\gamma/N}\|f\|_1^{-2\gamma/N}$.
Otherwise $Y\le C'R^{-N}\|f\|_1^2$ and $Y$ cannot increase.
Integration gives $Y\le C(t^{-N/\gamma}+R^{-N})\|f\|_1^2$.
By duality and splitting time in half, the $L^1$ to $L^\infty$ norm
is at most $C(t^{-N/\gamma}+R^{-N})$.

For each distinct start the original path stays in the region of
agreement up to time $t$ with probability tending to one as $R\to\infty$,
by continuity, noncollision and nonexplosion. The stopped laws agree by
local uniqueness. Symmetry and the bound therefore pass against compact
smooth tests by dominated convergence. Row continuity
extends the density bound to every start.

Put $A^2=\max_i|y_i|^\gamma$, $B^2=\max_i|x_i|^\gamma$.
Suppose $A>2B$. Split the transition at $h=t/2$ according as the
intermediate maximum of $|z_i|^\gamma$ exceeds $9A^2/16$ or not.
In the first part bound the second density by its supremum. In the
second part bound the first density and reverse the second by symmetry.
For $\lambda=1/(4ah)$ the gamma mixture in \eqref{lap} gives
\[
 \E_u e^{\pm\lambda U_h}=(1\mp ah\lambda)^{-b/a}
 \exp\big(\pm\lambda u/(1\mp ah\lambda)\big).
\]
The forward upper tail costs at most
$C_m\exp[-\lambda(9/16-1/3)A^2]$ by summing over coordinates.
For the reverse lower tail test a maximal coordinate of $y$. This gives
$C\exp[-\lambda(4/5-9/16)A^2]$. For $A\le2B$ use the supremum bound
and $\max_i V(y_i)\le1+4B^2$. Taking $c'$ sufficiently small with
$4c'\le c$ proves \eqref{tail}.
\end{proof}

\subsection{A compact evolution in logarithmic time}
For $s\ge0$ let $T_s$ act forward on measures by running the motion
for $e^s-1$ and multiplying the final positions by $e^{-s/\gamma}$.
By scaling this is a semigroup: the second physical interval in the
original units has length $e^s(e^u-1)$ for a further step $u$.
Its generator on tests is $\cL_m-\gamma^{-1}\sum_i x_i\cdot\nabla_i$.
Writing $Q_s$ for the corresponding random kernel, we have
\begin{equation}\label{ou}
 T_s\mu\tensor{m}=\E(\mu Q_s)\tensor{m},\qquad
 Q_s(x,\cdot)\ \stackrel{\rm law}{=}\ (y\mapsto e^{-s/\gamma}y)\push
 K_{e^s-1}(x,\cdot).
\end{equation}
We take $Q_0$ to be the identity. Independence on successive intervals
means composition in law as in Section~\ref{kernels}.

For some $c_0>0$ and $0<c\le c_0$,
\begin{equation}\label{lyap}
 T_s^*W_c\le m e^{Cs} W_{c e^{-s/2}}.
\end{equation}
Indeed, for one coordinate the drift of $V$ is at most $C_1-V$.
The diffusion term is bounded by $C|z|^\xi(1+|z|^2)^{\gamma/2-1}$
and the linear drift gives $-V+(1+|z|^2)^{\gamma/2-1}$.
The bracket rate is at most $C|z|^{\xi+2}(1+|z|^2)^{\gamma-2}\le C_2V$.
The same bounds hold after orthogonal projection of the noise, using
the absolute Hessian bound. For $\theta(s)=ce^{-s/2}$ the time derivative
minus the generator applied to $\exp(Cs+\theta(s)V)$, divided by that
function, is at least
\[
 C-C_1\theta+(\theta/2-C_2\theta^2/2)V.
\]
Choose $c_0$ small and $C$ large. Use this supersolution at remaining
time, stop on balls and apply Fatou's lemma. Summing over coordinates
proves \eqref{lyap}.

Fix $0<c<c_0/4$. For $s>0$ the transition rows vary continuously in
$L^1(W_c)$. Indeed dilation preserves total variation and \eqref{lyap}
with $2c$ bounds the weighted tails uniformly on bounded starts.
Divide each row by $W_c(x)$. Its weighted norm is at most
\[
 m e^{Cs}\exp\big[-c(1-e^{-s/2})\max_i V(x_i)\big].
\]
This tends to zero even if only one coordinate escapes.
The normalized rows thus have a finite $\epsilon$-net. Assign each row
to the first covering center, a measurable choice. Integrating those
centers against $W_c\dd\nu$ approximates $T_s\nu$ with error at most
$\epsilon\|\nu\|_{W_c}$. Thus $T_s$ is compact from weighted measures
to $L^1(W_c)$ and admits finite rank approximations in operator norm.
For fixed $s>0$, \eqref{tail} after dilation also bounds its density
by $C W_c(x)/W_{c'}(y)$ for some $c'>0$.

On $L^1(W_c)$ the semigroup is strongly continuous. For nonnegative
continuous compactly supported data the undilated forward evolution
equals the backward evolution almost everywhere by symmetry. The latter
converges pointwise to the data by path continuity. Integrating its
minimum with the data and using conservation of mass gives $L^1$
convergence. Dilation of densities is an $L^1$ isometry continuous at
scale one. The $2c$ bound controls weighted tails near time zero.
Linearity, density and \eqref{lyap} finish the argument.

\section{A cone for increments}\label{cone}
An increment gives a signed input of total mass zero. Its even tensor
powers need not be positive densities. They do, however, pair
nonnegatively with even powers of every real test. We use this order
instead of the pointwise order.

Fix $n=2p\ge2$. Let $\cX_n$ consist of the symmetric real densities
in $L^1(W_c)$ whose integral in each variable separately vanishes.
This is a closed subspace. In it define the closed convex cone
\[
 \cC_n=\overline{\left\{\sum_{j=1}^k b_j f_j\tensor n:
 b_j\ge0,\quad f_j\in C_c^\infty(\R^d;\R),\quad \int f_j=0\right\}}.
\]
Its span is dense in $\cX_n$. To see this, subtract in each variable
the corresponding marginal times a fixed smooth compact probability
density in that variable. These projections commute and are bounded:
replacing a coordinate by a point in a fixed compact set increases
$W_c$ by at most a constant factor. Follow them by symmetrization.
This bounded projection onto $\cX_n$ takes the dense span of smooth
compact products to sums of symmetrized products of zero-integral factors.
Polarization expresses each such product as a linear combination of
powers. Likewise the tests $h\tensor n$ with real $h\in C_c^\infty$
separate symmetric densities. Since they are nonnegative on $\cC_n$,
the cone contains no line. We call a continuous linear functional
positive if it is nonnegative on this cone.

The semigroup preserves $\cX_n$ by projection consistency and symmetry.
For a real zero-mass measure $\mu$ with $\int e^{cV}\dd|\mu|<\infty$,
we claim that $T_s\mu\tensor n\in\cC_n$ for $s>0$. Indeed
$f=\mu Q_s$ has a density almost surely by \eqref{l2} and Fubini
against $|\mu|$. Its variation is bounded by $|\mu|Q_s$.
By \eqref{lyap} for one and for $n$ coordinates,
\[
 \E\|f\|_{L^1(e^{cV})}<\infty,\qquad
 \E\|f\tensor n\|_{W_c}\le\langle T_s^*W_c,|\mu|\tensor n\rangle<\infty.
\]
One can take measurable densities by mollification on compact sets
and then truncation. Approximate $f$ in $L^1(e^{cV})$ by smooth compact
densities of integral zero, correcting the integral as above.
Since $W_c\le\prod_i e^{cV(x_i)}$, telescoping gives convergence of
their powers in $L^1(W_c)$. Thus $f\tensor n$ belongs to the cone
almost surely. Its expectation belongs to the cone by closed convexity.
Equation~\eqref{ou} proves the claim and continuity gives invariance.

\subsection{A positive quantity that survives every step}
Set $A(x,y)=-|x-y|^\gamma$ and
$A_p(x)=\prod_{j=1}^p A(x_{2j-1},x_{2j})$.
For a compactly supported real measure $f$ of mass zero,
\begin{equation}\label{energy}
 \ip A{f\tensor 2}=c_\gamma\int |\widehat f(k)|^2|k|^{-d-\gamma}\dd k.
\end{equation}
Indeed the integral of $1-\cos(k\cdot z)$ against this weight converges
at both ends and equals a positive constant times $|z|^\gamma$ by scaling
and rotation. Integrate first against the variation product to justify
Fubini. The constant term cancels. The argument also applies to measures
with finite absolute moment of order $\gamma$.

For a real smooth compact test $h$, Fourier inversion and Cauchy--Schwarz
give $|\ip h f|^2\le C_h\ip A{f\tensor 2}$ since
$\int |\widehat h(k)|^2|k|^{d+\gamma}\dd k<\infty$.
Taking powers and passing to the closed cone gives
\[
 0\le\ip{h\tensor n}g\le C_h^p\ip{A_p}g\qquad(g\in\cC_n).
\]
For $g\ne0$ some left pairing is positive. Moreover,
\begin{equation}\label{jensen}
 \ip{A_p}{T_s g}\ge e^{-ps}\ip{A_p}g.
\end{equation}
For a generator $g=f\tensor n$, the left side is the expectation of
$\ip A{(fQ_s)\tensor2}^p$. By \eqref{lap} and dilation the conditional
mean of the final pair distance to power $\gamma$ from separation $z$
is $e^{-s}|z|^\gamma+b(1-e^{-s})$, with $b$ from \eqref{bes}.
The constant drops out against $f\tensor2$. Jensen's inequality now
gives the estimate. Linearity and continuity extend it to the cone.
In particular $T_s$ cannot annihilate a nonzero cone element.

\subsection{Rearrangements}
We next show how a single deterministic map can make a positive
functional detect a given cone element. The maps we use are time-one
flows of smooth time-dependent divergence-free fields supported in a
common compact set and vanishing at the origin. Finite compositions
are allowed: reparametrize each flow smoothly to be constant near both
endpoints and concatenate.

\begin{lem}\label{mix}
Let $B$ be a ball centered at zero. Let $J$ be a probability kernel
on $B$ preserving Lebesgue measure. There exist maps $\Phi_j$ as above
supported in $B$ whose graph measures on $B$ converge weakly to
$\dd x\,J(x,\dd y)$. Extend $J$ by the identity outside $B$.
For $G\in L^1(W_c)$, applying $\Phi_j$ to every coordinate of $G$
converges against continuous tests bounded by $C W_c$ to applying
$J$ independently in each coordinate.
\end{lem}

\begin{proof}
Tile by cubes of side $\ell$ centered on $\ell\mathbb Z^d$.
Keep those whose centers lie more than two cube diameters inside $B$.
Their face graph is connected, since decreasing any absolute lattice
coordinate preserves the condition. The omitted volume tends to zero.
Divide the coupling masses between retained cubes by one cube volume.
The matrix has row and column sums at most one. The two lists of deficits
have equal total. Add their outer product divided by that total if it
is positive. The added mass in volume units is at most the omitted volume.

For fixed tiling subdivide every cube into $M=k^d$ equal subcubes.
Multiply the matrix by $M$ and round entries down. Fill the remaining
integer row and column deficits by matching their units in any order.
The total rounding error after division by $M$ is at most twice the
number of entries divided by $M$. The integer counts specify a permutation
of subcubes by assigning disjoint source and destination slots.
Taking $k$ sufficiently large at each mesh makes this error tend to zero.
For a continuous test on $\overline B^2$ the remaining error is bounded
by its oscillation on cube pairs times $|B|$, apart from the omitted mass.

It suffices to implement a swap of two face neighbors up to arbitrarily
small volume error. Such transpositions generate every permutation on
the connected graph, by moving along paths and back. In the plane of
the joining axis and a second axis, center coordinates on the double
rectangle of half-widths $a_1,a_2$. Use the Hamiltonian
\[
 H(x,y)=\big((x/a_1)^{2l}+(y/a_2)^{2l}\big)^{1/l}.
\]
Each positive level is a smooth closed orbit. Homogeneity of degree
two makes the period independent of level. Central inversion commutes
with the motion and exchanges the two halves of each orbit, so half a
period acts by central inversion. Multiply the planar field by a smooth
cutoff supported in $0<H<1$ and equal to one on
$\varepsilon\le H\le 1-\varepsilon$ for small $\varepsilon>0$. In the other
coordinates multiply by a smooth interior cutoff. The field remains
divergence-free. As $l$ grows, $H<1$ fills the rectangle up to vanishing
area. Narrowing the cutoff layers then gives the swap except on a set
of arbitrarily small volume.

To fix the ambient origin, take a primitive of the level cutoff, zero
above one. Its composition with $H$ gives a smooth Hamiltonian, constant
near the planar center. Include the transverse cutoff and multiply this
Hamiltonian by a smooth factor zero near the origin and one outside a
small ball there. Take the planar Hamiltonian field after multiplication.
Only trajectories entering that ball can change. Their starts lie within
a constant times its radius of the curve of backward images of zero,
by the Lipschitz bound for the unmodified inverse flows. This tube has
vanishing volume since $d\ge2$ and the curve has finite length. For
each finite permutation sum the errors of the swaps, using volume
preservation. This proves graph convergence.

For compactly supported continuous input densities, products of the
graph measures converge by approximation with sums of product tests
on compact sets. Outside $B$ the graph is fixed. For general $G$ use
weighted $L^1$ approximation. Moving coordinates inside $B$ increases
$W_c$ by at most a fixed factor, uniformly in the maps and the kernel.
\end{proof}

Let $0\ne G\in\cC_n$. Suppose a continuous function $F$ with
$|F|\le C W_b$, $0<b<c$, represents a nonzero positive functional on
$\cX_n$. We claim that some such map satisfies
\begin{equation}\label{meeting}
 \int F(\Phi(x_1),\ldots,\Phi(x_n))G(x)\dd x>0.
\end{equation}
Choose smooth compact $h,f$ with $\int f=0$,
$\ip{h\tensor n}G>0$ and $\ip F{f\tensor n}>0$ by separation and density.
On a large centered ball $B$ containing both supports put
\begin{equation}\label{rankone}
 J(x,\dd y)=\frac{1+\eta(h(x)-h_B)f(y)}{|B|}\mathbf1_B(y)\dd y,
 \qquad h_B=|B|^{-1}\int_B h.
\end{equation}
Choose $\eta>0$ with $2\eta\|h\|_\infty\|f\|_\infty<1$.
On $B$ this kernel preserves volume. First use the displayed formula
for all inputs, even outside $B$. The pairing after independent application
in every coordinate equals
\[
 (\eta/|B|)^n\ip{h\tensor n}G\ip F{f\tensor n}.
\]
Every other term misses an input coordinate and integrates to zero.
Restoring the identity outside $B$ changes the pairing only when some
input lies outside. There the largest output radius cannot exceed the
largest input radius under either rule. Thus for radius $R$ the error
is at most $2C\|G\|_{W_c}e^{-(c-b)R^\gamma}$. This decays faster than
$|B|^{-n}$. Apply Lemma~\ref{mix} to obtain \eqref{meeting}.

\subsection{A short pulse of drift}\label{tilt}
We now transfer the deterministic pairing to the random evolution.
The cost of a fast rearrangement can grow without bound. We therefore
choose the pulse duration before choosing the noise approximation.

\begin{lem}\label{improve}
Let $0\ne g\in\cC_n$ and let $P$ be a positive functional on $\cX_n$.
If $s>0$ and $T_{s/2}^*P\ne0$ on this space, then $\ip P{T_s g}>0$.
\end{lem}
\begin{proof}
Put $u=s/2$. Extend $P$ by Hahn--Banach to the weighted space and
apply $T_u^*$ to its function representative. The result $F$ is
continuous by Lemma~\ref{heat} and truncation using \eqref{lyap}
with a slightly larger exponent (choose $c<c_0$). Also
$|F|\le C W_b$ with $b=c e^{-u/2}$. Its restriction is positive
by cone invariance. Suppose $\ip F{T_u g}=0$.

Project the driving noise onto the first $M$ elements of a smooth
orthonormal basis in frequency space, with each element supported
away from zero in a compact set. Such a basis follows by orthogonalizing
a dense sequence of test functions. Write $X_M(t,x)$ for the resulting
scale process from $x$, with the same noise for all coordinates.
Then
\[
 Y_M=\int F(X_M(u,x))g(x)\dd x\ge0\quad\text{almost surely}.
\]
Indeed, for a generating power the common map sends the one-point
factor to a compactly supported zero-mass measure. For fixed $M$ the
coefficients are Lipschitz. The usual difference estimate from It\^o's
formula gives $\E|X_M(u,x)-X_M(u,y)|^{2k}\le C_{M,k,u}|x-y|^{2k}$.
Taking $2k>d$ on one coordinate gives a continuous version by Kolmogorov's
criterion. Smooth the compact pushforward measure by convolution and
use continuity of $F$ to pass positivity to its tensor power.
Linearity and approximation in $L^1(W_c)$ give the assertion for $g$,
since \eqref{lyap} bounds the expected absolute approximation error.

The projected covariances converge locally uniformly by continuity
of the noise coefficients in the noise Hilbert space. The path
convergence argument off collisions thus applies with the linear drift
(or remove that drift by deterministic dilation and time change).
Choose $q>1$ and $\beta$ with $qb<\beta<c$. By \eqref{lyap},
$\E|F(X_M(u,x))|^q\le C W_c(x)$. Thus $\E Y_M\to0$ by truncation
and dominated convergence. Jensen's inequality against normalized
$|g|$ bounds $\E|Y_M|^q$ uniformly. Hence $Y_M\to0$ in $L^r$
for $1<r<q$.

Fix a field $v_t$ generating an allowed map $\Phi$. Choose its
noise control $h_t$ by Fourier inversion as in the covariance
construction. Division by the noise multiplier costs a constant
times $\int |k|^{d+\xi}|\widehat v_t(k)|^2\dd k$ in squared norm.
The transverse projection fixes the transform and the subtraction at
zero leaves $v_t$ unchanged. Write $v_{M,t}$ for the field from the
projected control. It converges locally uniformly in space and time
since $t\mapsto h_t$ is continuous. Moreover
$|v_{M,t}(z)|\le C|z|^{\xi/2}$ by the covariance bound.

On the last $\epsilon<u$ units of time use the control
$a(u-\epsilon+\epsilon t)=h_t/\epsilon$, $0\le t\le1$, zero earlier.
The density $\exp(W(a)-\|a\|^2/2)$ shifts the Gaussian noise by $a$:
completing the square gives this on every finite family of coordinates,
which determines the law. For fixed $\epsilon$ the density has all
finite moments independent of $M$. Thus the shifted expectation of
$Y_M$ tends to zero by H\"older. For $\epsilon_j\downarrow0$ choose
$M_j\ge j$ so that this expectation is below $1/j$.

The unshifted prefix ends at $u-\epsilon_j$. Its endpoint converges
in law to the original process at $u$ for almost every start by path
convergence. On the unit interval the pulse has drift
$v_{M_j,t}(z)-\epsilon_j z/\gamma$ and noise scaled by
$\sqrt{\epsilon_j}$. On any fixed ball the martingale maximal inequality
bounds the expected squared supremum of the stopped noise integral by
$C\epsilon_j$. Compare with the deterministic flow using the Lipschitz
constant of $v$, not that of its projections. Gronwall's inequality
gives convergence in probability to the deterministic endpoint uniformly
for starts in compact sets. Indeed, choose the stopping ball to contain
all corresponding deterministic paths with unit margin. The same
estimate then makes the exit probability tend to zero.

For the tails, $|v_{M,t}\cdot\nabla V|\le C V^{1/2}$ since
$\xi/2+\gamma-1=\gamma/2$. Use remaining time $r$ on the pulse and set
$\theta(r)=qb+(\beta-qb)r$. For $\exp(Kr+\theta(r)V)$ the time
derivative minus the pulse generator, divided by the function, is at least
\[
 K+(\beta-qb)V-C\beta V^{1/2}-C\epsilon_j
\]
by the calculation for \eqref{lyap}. Take $K$ large independently of
$j$. This bounds the conditional final $q$th moment of $F$ by $C W_\beta$
at the pulse start. Applying \eqref{lyap} on the prefix gives uniform
integrability against the product of the shifted law and $|g(x)|\dd x$.
Consequently the shifted expectations converge to
\[
 \int F(\Phi(y_1),\ldots,\Phi(y_n))(T_u g)(y)\dd y=0.
\]
Since the energy estimate gives $T_u g\ne0$, this contradicts
\eqref{meeting}.
\end{proof}

\subsection{The principal exponent}
By compactness, only finitely many modes can contribute to the leading
term. Positivity rules out polynomial factors and oscillations in that
term. We use cone interiors only in finite dimension.

\begin{prop}\label{pf}
There are a nonzero $G_n\in\cC_n$ and a positive functional $H_n$
with $H_n(G_n)=1$ such that, in operator norm on $\cX_n$,
\begin{equation}\label{spectral}
 e^{\lambda_n s}T_s=G_n H_n+O(e^{-\delta_n s})
 \qquad(s\to\infty),\qquad \delta_n>0.
\end{equation}
Both factors are rotation invariant. The functional $H_n$ is strictly
positive on $\cC_n\setminus\{0\}$. We have $1\le\lambda_n\le n/2$.
\end{prop}
\begin{proof}
Write $T=T_1$. Follow the finite rank approximations of $T$ by the
bounded marginal projection and symmetrization. Thus on the complexified
space we can write $T=B+UV$, where $V$ maps into a finite dimensional
space, $U$ maps back and $\|B\|<a<e^{-p}$. For $|z|>a$ put
$R=(z-B)^{-1}$. Multiplication gives
\[
 (z-T)^{-1}=R+RU(I-VRU)^{-1}VR.
\]
The determinant of $I-VRU$ tends to one at infinity. Its zeros are
isolated. At each zero a nonzero null vector $v$ gives an eigenvector
$RUv$ since $VRUv=v$. The matrix inverse formula gives a pole of finite
order, with finite rank negative Laurent coefficients by Taylor expansion.

Integrate $z^k(z-T)^{-1}$ around a large circle and divide by $2\pi i$.
The geometric series gives $T^k$. Move the circle to radius
$b\in(a,e^{-p})$ avoiding poles. The new integral is $O(b^k)$.
These contour identities follow by testing against scalar functionals.
At a pole $\alpha$ of order $m$ write $P_\alpha$ for the resolvent
residue. Multiplication by $z-T$ gives the coefficients of
$(z-\alpha)^{-j-1}$ as $(T-\alpha)^jP_\alpha$ for $0\le j<m$,
with $(T-\alpha)^mP_\alpha=0$. On each generalized $\alpha$-vector
the resolvent series in $(T-\alpha)/(z-\alpha)$ terminates after
factoring out $(z-\alpha)^{-1}$. Thus $P_\alpha$ acts there as the
identity and the other residues vanish there. Each pole contributes
$T^kP_\alpha$ to the contour shift. All projections commute with $T_s$.

By \eqref{jensen} the largest pole modulus $\rho$ outside this circle
must satisfy $\rho\ge e^{-p}$. Otherwise even polynomial factors in
the finite sum cannot give the energy lower bound. Let $E$ sum the
projections at modulus $\rho$. Conjugation preserves this sum, so we
can work on the real space. The operators $\rho^{-k}T^k(I-E)$ decay
exponentially in norm.

Choose integers $k\to\infty$ along which all $(\alpha/\rho)^k$ for
$|\alpha|=\rho$ tend to one. Take differences of widely separated
indices in a convergent subsequence of the simultaneous powers.
If the largest Jordan block on the range of $E$ has size $j+1>1$,
then along this sequence
\[
 k^{-j}\rho^{-k}T^k\longrightarrow N\ne0,\qquad N^2=0.
\]
Indeed the limit on a largest block is $(T-\alpha)^j/(j!\alpha^j)$,
and it vanishes on smaller blocks. The limit preserves the cone and
commutes with $T$. Choose $g\in\cC_n$ with $Ng\ne0$ by dense span,
then a positive test $P$ with $P(Ng)>0$. Since $T_{1/2}^2=T$ is
invertible on the range of $E$, $T_{1/2}^*N^*P\ne0$.
Lemma~\ref{improve} gives $P(NTNg)>0$, contrary to $N^2=0$.

Hence along the same sequence $\rho^{-k}T^k\to E$. On the real range
of $E$ the cone $E\cC_n=\cC_n\cap E\cX_n$ is closed, pointed and
spanning. The powers with index $k-1$ show that $(T/\rho)^{-1}$
preserves this cone too. But $T$ sends each nonzero cone element there
into the interior relative to the range. Indeed any nonzero positive
functional on the range extends by composition with $E$ and satisfies
the hypothesis of Lemma~\ref{improve} by the same invertibility.
A boundary point admits a nonzero supporting functional vanishing there.
In dimension at least two there is a nonzero boundary point: join an
interior direction to its negative on the unit sphere. A cone
automorphism preserves the boundary, a contradiction.

Thus $E=G_nH_n$ with the stated normalization and positivity.
The eigenvalue on this line is $\rho$ by positivity. Applying
Lemma~\ref{improve} to $H_n$ gives strict positivity. Strong continuity
and the semigroup law give the multiplier $e^{-\lambda_n s}$ on this
line, where $\lambda_n=-\log\rho\le p$. Local boundedness on $[0,1]$
extends the integer estimate to \eqref{spectral}. Rotations commute
with the semigroup and preserve the cone. Their multipliers form a
compact subgroup of the positive reals, hence equal one. Invariance
of the projection then gives invariance of $H_n$.

For any nonzero positive functional $F$ we also have
\begin{equation}\label{strictdual}
 F(G_n)>0.
\end{equation}
Indeed strong continuity gives $T_{s/2}^*F\ne0$ for sufficiently small
$s>0$. Apply Lemma~\ref{improve} to $G_n$. At order two equality in
\eqref{jensen} for $G_2$ gives $\lambda_2=1$. Take a nonzero smooth
compact zero-mass density $f$ and a nonconstant real smooth compact
test $\varphi$. The positive test $\varphi\tensor n$ is nonzero on
$\cX_n$, as two bumps of opposite mass at different test values show.
Thus \eqref{spectral} gives a positive leading coefficient at rate
$\lambda_n$ for $\E|\ip\varphi{fQ_s}|^n$. Since the absolute pairing
is bounded by $\|\varphi\|_\infty\|f\|_1$, comparison with the second
moment gives $\lambda_n\ge1$.
\end{proof}

\subsection{Starting from signed measures}
We need the leading coefficient even for two point masses of opposite
sign. Extend $H_n$ to the weighted space as before. For $s>0$ apply
$e^{\lambda_n s}T_s^*$ to its representative, symmetrize and apply
in each slot the difference that subtracts the value at zero.
The result $L_s$ represents $H_n$ by marginal cancellation. It is
continuous and bounded by $C_s W_{c e^{-s/2}}$ as in Lemma~\ref{improve}.
All $L_s$ coincide. Test their difference against symmetrized products
of mollified differences $\delta_{x_i}-\delta_0$. Shrinking the mollifier
recovers the value at $x$ since each kernel vanishes on every zero slot.
Write $L$ for the common kernel. Thus $|L|\le C_b W_b$ for every $b>0$.

For a finite signed measure $\mu$ of mass zero with
$\int e^{aV}\dd|\mu|<\infty$ for some $a>0$, put
\[
 h_n(\mu)=\ip L{\mu\tensor n},\qquad h_0=1,\qquad\lambda_0=0.
\]
The same uniqueness argument applies to $e^{\lambda_n s}T_s^*L$
after taking differences. Integrate against $\mu\tensor n$ to obtain
\begin{equation}\label{heig}
 \E h_n(\mu Q_s)=e^{-\lambda_n s}h_n(\mu).
\end{equation}
Here \eqref{lyap} with $b<\min(a,c)$ gives the exponential moment
almost surely and justifies Fubini in the product identity.

For $t$ large enough that $ce^{-t/2}<a$, $T_t(\mu\tensor n)$ belongs
to the cone. Truncate on balls and restore zero mass at the origin.
For these compact measures the cone argument applies directly.
Telescoping and \eqref{lyap} give weighted norm convergence after
evolution. The energy estimate passes to the limit too. For $\mu\ne0$
the Fourier integral in \eqref{energy} is positive by uniqueness of
the Fourier transform. Hence the evolved tensor is nonzero and
\eqref{heig} gives $h_n(\mu)>0$. Starting \eqref{spectral} at this
fixed $t$ gives, for $\varphi$ as above,
\begin{equation}\label{decay}
 e^{\lambda_n s}\E|\ip\varphi{\mu Q_s}|^n
 \longrightarrow h_n(\mu)\ip{\varphi\tensor n}{G_n}>0.
\end{equation}

\section{Why concavity is strict}\label{strict}
Fix even $n\ge2$ and put $\ell=n-2$, $m=n+2$. Cauchy--Schwarz
in \eqref{decay} gives $2\lambda_n\ge\lambda_\ell+\lambda_m$.
Even a strict inequality between the moments at every finite time
does not exclude equality of the rates. We first show that each
nonzero density loses something in one step. We then bound the loss
on the densities that contribute to the leading term.

\begin{lem}\label{nonprop}
Let $f$ be a nonzero real density of integral zero with
$\int e^{aV}|f|<\infty$ for some $a>0$. No constant $A$ satisfies
$h_m(fQ_1)=A h_\ell(fQ_1)$ almost surely.
\end{lem}
\begin{proof}
Suppose $h_m(fQ_1)=A h_\ell(fQ_1)$ almost surely. By \eqref{heig},
$0<A<\infty$. Write $L_j$ for the continuous kernel representing
$h_j$, with $L_0=1$. Replace $Q_1$ in the difference by the common
projected flow of Section~\ref{tilt} and call the result $D_M$.
Then $\E D_M^2\to0$. Indeed, each term of the expanded square tests
at most $2m$ labels against a product of two kernels. The input
variation gives zero mass to collisions and zero coordinates.
Choose $4b<a$ below the weight thresholds for these orders.
The squared product is bounded by $C W_{4b}$, so \eqref{lyap}
allows truncation uniformly in $M$. Path convergence and the product
identity now give the asserted limit.

This time put the pulse for $\Phi$ at the start of the unit interval.
For fixed duration $\epsilon$, Cauchy--Schwarz bounds the shifted
mean of $D_M$ in absolute value by its original $L^2$ norm times
the $L^2$ norm of the Gaussian density. Thus for $\epsilon_i\downarrow0$
we can choose $M_i\ge i$ so that the shifted means tend to zero.

For $j=\ell,m$ with $j>0$, condition on the pulse endpoint $Y_i(x)$
from a distinct nonzero tuple $x$ of length $j$. The remaining noise
is independent. The conditional mean of the final test equals
\[
 (T^{(M_i)}_{1-\epsilon_i})^* L_j(Y_i(x)),
\]
where the superscript denotes the projected evolution. The pulse
estimate gives $Y_i(x)\to\Phi^{\times j}(x)$ in probability. The
limit still avoids collisions and zero. For any sequence of starts
approaching this tuple the remaining motion converges in law to the
original motion of length one. Indeed local covariance convergence
and uniqueness give convergence up to localization away from collisions
and zero. By continuity and noncollision the limiting path stays in
such compact sets with probability tending to one as the sets expand.
Path convergence allows the varying final time.

For bounded continuous tests, applying this argument along almost
surely convergent subsequences gives convergence of the conditional
means in probability. For $L_j$, use \eqref{lyap} on the remaining
interval with exponent $2b$, then the pulse estimate with
$2b<\beta<4b$. This bounds the second moment by $C W_\beta(x)$.
Thus truncation and integration against the input variation are valid.
Using \eqref{heig} after the pulse gives
\[
 e^{-\lambda_m}h_m(\Phi\push f)
 =A e^{-\lambda_\ell}h_\ell(\Phi\push f)
\]
for every allowed map, including the case $\ell=0$ with constant test.

Choose smooth compact zero-integral functions $h,g$ with $\int hf\ne0$
and $g\ne0$. Otherwise, if no such $h$ exists, $f$ is constant as a
distribution and hence zero. On a large ball $B=B_R$ centered at zero
use the transition density $(1+\eta h(x)g(y))/|B|$, with the identity
outside. Fix $\eta>0$ small enough for positivity. Both marginals
are Lebesgue measure. Lemma~\ref{mix} transfers the equality to this
transition applied to $f$. The output is
\[
 |B|^{-1}t g+f\mathbf1_{B^c}
 -|B|^{-1}\mathbf1_B\int_{B^c} f,\qquad t=\eta\int hf\ne0.
\]
The sum of the last two terms has $e^{bV}$-weighted variation at most
\[
 C\exp(-(a-b)(1+R^2)^{\gamma/2}).
\]
By multilinearity their contribution
to either evaluation decays faster than any inverse power of $R$.
Multiply by $|B|^\ell$ and let $R\to\infty$. The left side tends to zero.
The right side tends to $A e^{-\lambda_\ell}t^\ell h_\ell(g)>0$.
\end{proof}

\subsection{The loss persists under iteration}
Suppose $2\lambda_n=\lambda_\ell+\lambda_m$. Define
\[
 J(f)=\sqrt{h_\ell(f)h_m(f)},\qquad
 B(f)=J(f)-e^{\lambda_n}\E J(fQ_1).
\]
Both have degree $n$. By \eqref{heig} and the equality condition in
Cauchy--Schwarz, Lemma~\ref{nonprop} gives $B(f)>0$ for every $f$
as in that lemma. Start with a nonzero smooth compact zero-integral
$f_0$ and iterate independent copies of $Q_1$ to get $f_k$.
The row estimates give exponential moments at each finite step.
Conditioning and telescoping give
\begin{equation}\label{tel}
 \sum_{k\ge0}e^{k\lambda_n}\E B(f_k)\le J(f_0).
\end{equation}

We need a norm that controls the possible escape of these densities.
For sufficiently small $b>0$ take $\mathcal H=L^2(e^{bV}\dd x)$.
We claim
\begin{equation}\label{tracebound}
 \sup_{k\ge1}e^{k\lambda_n}\E\|f_k\|_{\mathcal H}^n<\infty.
\end{equation}
By \eqref{spectral} at $k-1$ and the last unit of smoothing in
\eqref{tail}, $e^{k\lambda_n}\E f_k\tensor n$ has density bounded
in absolute value by $C/W_{c'}$ for some $c'>0$. This almost everywhere
bound cannot be evaluated directly on a diagonal. Convolve each slot
with the same smooth probability mollifier of radius at most one.
The bound becomes $C/W_{c'/2}$ everywhere since
$V(z+u)\ge V(z)/2-C$ for $|u|\le1$.

On a bounded region expand the $p$th power of the mollified squared
norm. Fubini applies by the variation bound $\|f_0\|_1$ and boundedness
of the fixed mollifier. The normalized expectation integrates the
convolved tensor at $(z_1,z_1,\ldots,z_p,z_p)$ with weight
$\exp(b\sum_i V(z_i))$. For $nb<c'$ the resulting bound is integrable
on the full space since $\sum_i V(z_i)\le p\max_i V(z_i)$.
Increase the region to the full space. Fatou's lemma as the radius
shrinks gives \eqref{tracebound}: a finite lower limit of the norms
gives a weakly convergent subsequence in $\mathcal H$, whose distributional
limit identifies the density.

On the weakly compact unit ball of the zero-integral subspace of
$\mathcal H$, the loss $B$ is continuous. Indeed Cauchy--Schwarz gives
uniform variation tails with any weight exponent below $b/2$. Weak
convergence tests all bounded continuous functions. To handle $h_j$,
truncate $L_j$ to a compact box and approximate uniformly there with
finite sums of continuous product tests, using compact cutoffs.
The errors before and after applying $Q_1$ tend to zero uniformly in
mean. For the latter use \eqref{lyap} against the variation tensor
with an exponent between the kernel growth exponent and $b/2$.

The joint moments of finitely many bounded continuous evaluations
after $Q_1$ converge by the product identity and continuity of the
particle transitions. Product input measures converge by the same
compact approximation and tail bound. The evaluations are uniformly
bounded, so their moments give convergence in law. Take positive parts
of the polynomial approximations before taking roots. Cauchy--Schwarz
and $|\sqrt u-\sqrt v|^2\le|u-v|$ for $u,v\ge0$ control the mean error
in the product of roots. This proves continuity, since the weak ball
is metrizable by separability.

Fix the test $\varphi$ in \eqref{decay}. For each $\delta>0$ we obtain
\[
 |\ip\varphi f|^n\le\delta\|f\|_{\mathcal H}^n+C_\delta B(f).
\]
Indeed on the unit ball where the left side is at least $\delta$,
the loss has a positive minimum if the set is nonempty. Scale by
homogeneity. Apply this inequality to $f_k$, take expectations and
multiply by $e^{k\lambda_n}$. The loss term tends to zero by \eqref{tel}.
By \eqref{tracebound} the other term is at most $C\delta$ independently
of $k$. Letting $\delta$ decrease to zero contradicts \eqref{decay}.
Thus $2\lambda_n>\lambda_\ell+\lambda_m$. The successive differences
are strictly decreasing. A nonpositive difference forces eventual
negative rates, contrary to Proposition~\ref{pf}. Hence the rates
increase strictly.

\section{Stationary structure functions}\label{station}
Set $L=1$ for now. We first construct the stationary law by integrating
the source over the past. At orders above two, strict concavity lets
us discard the most recent forcing interval after rescaling. At order
two we instead subtract an angular average.

\subsection{A bound on the remote past}
Allow $\kappa\ge0$ and let $Z$ denote the difference of two labels.
For $g(r)=C(1+r)^{-d-\epsilon}$ dominating $|\chi|$, set
\[
 U_\kappa[g](r)=\int_r^\infty
 \frac{\int_0^s g(v)v^{d-1}\dd v}
 {s^{d-1}((d-1)s^\xi+2\kappa)}\dd s.
\]
At $\kappa=0$ the integrand is $O(s^{1-\xi})$ near zero and
$O(s^{1-d-\xi})$ at infinity. Thus $U_0[g]$ is bounded and tends
to zero at infinity. The potentials converge uniformly to it as
$\kappa\downarrow0$ by dominated convergence. Write $U_\kappa=U_\kappa[g]$.
Differentiation gives $-g$ under the radial pair generator. For
$\kappa>0$ both $U_\kappa'(r)/r$ and $U_\kappa''(r)$ tend to
$-g(0)/(2\kappa d)$ at zero. Thus It\^o's formula gives
\[
 \E_z\int_0^T g(|Z_t|)\dd t
 = U_\kappa(|z|)-\E_z U_\kappa(|Z_T|).
\]
Boundedness and nonexplosion remove the stop at large radius.
Section~\ref{entrance} extends this identity to zero diffusivity,
including $z=0$. Conditioning at $T$ bounds the expected integral
after $T$ by $\E_z U_0(|Z_T|)$. At zero diffusivity this bound
tends to zero locally uniformly in $z$: the scaled start tends to
zero and the limiting scaled radius has no atom at zero by \eqref{lap}.
Finite-time convergence gives the same conclusion for the limit
superior as $\kappa\downarrow0$ followed by $T\to\infty$.

\subsection{Transported Gaussian forcing}
For finite signed probes $\mu$ use common interval kernels on grids
of elapsed times into the past. Independent kernels on disjoint
intervals give consistent laws under refinement by \eqref{mom}.
Write $K_{0,t}$ for their composition and put
\[
 \nu_t=\mu K_{0,t},\qquad B_t(\mu)=
 \int\chi(x-y)\nu_t(\dd x)\nu_t(\dd y).
\]
The common reference translation cancels. Positive definiteness and
atomic approximation give $0\le B_t\le\chi(0)\|\mu\|_{\TV}^2$.
Mixed second moments use four labels up to the earlier time and two
thereafter. Continuity of the transitions gives mean-square continuity,
hence continuity in every finite $L^p$ by boundedness. Thus the Riemann
sums converge on finite intervals. One countable union of grids suffices
for any sequence of partitions and the mixed moments identify the limit.

Given the kernels, independent centered Gaussian forcing increments
on the grid contribute variances $B_t(\mu)\Delta t$. Polarization
gives the joint covariance for any finite list of probes. Positive
semidefiniteness persists in the limit. Write
$\mathcal V(\mu)=\int_0^\infty B_t(\mu)\dd t$. We justify this limit
below. The resulting conditional Gaussian law gives
\begin{equation}\label{wick}
 S_n(re;1)=(n-1)!!\,\E\mathcal V(\delta_{re}-\delta_0)^p,
 \qquad n=2p,
\end{equation}
at zero diffusivity.

Order the $p$ times in the variance moment. At the first time evaluate
one pair and restart the remaining labels. With $F_0=1$ this yields
$\E\mathcal V(\mu)^p=\ip{F_n}{\mu\tensor n}$, where
\begin{equation}\label{hopf}
 F_n=p\int_0^\infty P_t^{(n)}
 \big[\chi(x_1-x_2)F_{n-2}(x_3,\ldots,x_n)\big]\dd t.
\end{equation}
Indeed on a finite horizon the remaining horizon decreases by $t$.
There are $p$ choices of the first pair, equivalent against the tensor
input. Replacing every source by its absolute value costs at most
$p!\|U_0\|_\infty^p$ by induction. For the moment of the tail beyond
$T$ the first time exceeds $T$. Replace one potential bound by the
expected pair integral after $T$ and integrate against $|\mu|\tensor n$.
This tends to zero at each fixed diffusivity by integrability. The
preceding tail estimate also controls the iterated limit. This proves
convergence in every finite $L^p$ and justifies \eqref{hopf}.

On finite horizons all joint moments of the covariance entries
converge as $\kappa\downarrow0$ by the ordered integrals and particle
convergence. Boundedness determines their joint law there. The tail
estimate then gives convergence of the Gaussian mixtures and their
moments on the infinite horizon. At $\kappa=0$ the functions $F_n$
are continuous by finite-time continuity and locally uniform tail control.

Splitting the grid at any $a>0$ gives the stationarity identity.
Conditionally on the recent kernels, the older contribution has the
same covariance law as an independent copy evaluated at $\nu_a$.
This follows by composition on finite grids and passage to the limit
using the uniform variation bound and dominated convergence for the
tails. Adding the independent recent forcing thus preserves the one-time
law in the particle convention. This construction does not require
uniqueness among arbitrary weak scalar solutions.

\subsection{Orders above two}
Now fix $\kappa=0$, $\mu=\delta_{re}-\delta_0$ and
$m_e=\delta_e-\delta_0$. By scaling and \eqref{ou}, $\nu_t$ has the
law of $m_e Q_s$ dilated by $D_t=(t+r^\gamma)^{1/\gamma}$, where
$s=\log(1+t/r^\gamma)$. Thus $\E B_t^p$ tests $T_s(m_e\tensor n)$
against a product of $p$ factors $\chi(D_t(x-y))$ on disjoint pairs.
The product is bounded by $\chi(0)^p$. One unit of smoothing gives
a weighted norm bound independent of $e$ by rotation. Apply
\eqref{spectral} thereafter and use boundedness for $s\le1$ to get
\begin{equation}\label{sourcebound}
 \E B_t^p\le C(1+t/r^\gamma)^{-\lambda_n}.
\end{equation}
For the older contribution after $a>0$, stationarity gives the same
tensor pairing at $t=a$ with test $F_n(D_a\,\cdot)$. Hence
\begin{equation}\label{late}
 \lim_{r\downarrow0}r^{-\gamma\lambda_n}
 \E\left(\int_a^\infty B_t\dd t\right)^p
 =a^{-\lambda_n}h_n(m_e)\ip{F_n(a^{1/\gamma}\,\cdot)}{G_n}>0.
\end{equation}
The remainder is uniform in $e$ and rotation invariance removes $e$
from $h_n(m_e)$. Bounded continuity gives convergence against $G_n$.
The limiting test is positive on the cone by the variance formula
applied to dilated probes. It is nonzero: choose two points whose
scaled difference gives a covariance below $\chi(0)$, possible by decay.
Smooth their point difference. Continuity preserves positive initial
variance rate and hence positive expected integrated variance on a short
interval. Now use \eqref{strictdual}.

For $p>1$ strict concavity gives $\lambda_n/p<1$. Minkowski's inequality
and \eqref{sourcebound} yield
\begin{equation}\label{early}
 r^{-\gamma\lambda_n/p}\left\|\int_0^a B_t\dd t\right\|_p
 \le C\int_0^a t^{-\lambda_n/p}\dd t\longrightarrow0
 \qquad(a\downarrow0).
\end{equation}
Thus the rescaled full norms have a common finite limit by uniform
approximation. Any fixed older contribution bounds it below by a
positive number.

\subsection{Order two}
At $p=1$ the bound in \eqref{early} fails to integrate. Put
$A_r(e,u)=\E B_{r^\gamma u}(\mu)$ and denote spherical averages by
an overbar. All directions use the same test
$\chi(r(1+u)^{1/\gamma}(x-y))$. The leading terms in \eqref{spectral}
cancel after subtraction of the angular mean because $h_2(m_e)$ is
rotation invariant. For $\log(1+u)\ge1$ the remainder gives
\begin{equation}\label{smallchi}
 |A_r(e,u)-\overline A_r(u)|\le C(1+u)^{-1-\delta_2}.
\end{equation}
Increase $C$ for the bounded initial interval. For each fixed $u$ the
test tends to $\chi(0)$ uniformly on compact sets. The evolved tensors
have uniformly tight variations by rotation and annihilate constants.
Thus the difference tends to zero uniformly in $e$. Integrating in $u$
shows that $r^{-\gamma}S_2$ differs from its angular mean by $o(1)$.

By rotation covariance the angular mean of $S_2$ is
$2(U_0[\overline\chi](0)-U_0[\overline\chi](r))$ from the two
diagonal and two cross terms. The potential identity applies by
linearity and domination by $g$. Its inner integral is
$\chi(0)s^d/d+o(s^d)$. Therefore
\[
 S_2(re;1)\sim\frac{2\chi(0)}{d(d-1)\gamma}r^\gamma.
\]
Finally scaling space by $L$ multiplies each source time by $L^\gamma$.
Equation~\eqref{wick} gives \eqref{ans} with $\zeta_n=\gamma\lambda_n$.
It remains to determine whether these rates stay bounded.

\section{Reaching another cloud at and below the threshold}\label{reach}
Suppose $\xi\le1$, so $\gamma\ge1$. We want to compare the null sets
of two rows of the same random kernel. We bias a sample by selecting
among finitely many descendants. An event of conditional probability
zero for an ordinary sample still has probability zero after selection.
The number of descendants need not stay bounded.

\subsection{Finite choices}
Fix a unit vector $e$. Use independent kernels on successive intervals.
At each branch sample descendants independently given the kernel and
their starting positions. Generate the whole finite tree before choosing
among the leaves. Our rules compare projections along $e$ and break
ties by index. Given the kernels, every specified leaf has the ordinary
composed law. Thus the selected law is bounded by that law times the
number of leaves, by the union bound.

Scale a unit-time rule to duration $h$ and denote its output from $x$
by $Y$. Add an ordinary sample $Z$ from $x$ in the same environment.
The law of $h^{-1/\gamma}(Y-Z)$ does not depend on $h$ or $x$.
Indeed at each stage \eqref{mom} gives the joint transition of the
children. The law of their differences depends only on the starting
differences, and scaling preserves all comparisons. This argument
does not assume translation invariance of a realized kernel.
Summing over leaves bounds the second moment by a finite multiple of
the second moment of an ordinary pair from coincidence.

By symmetry under orthogonal maps fixing $e$, the mean scaled
difference is $ve$ for some $v$, called the speed of the rule.
The ordinary sample is a martingale in time. Its second moment $M$
satisfies $M'\le C M^{\xi/2}$ by the generator and Jensen's inequality.
Integrating first this inequality and then the bracket rate gives
$\E|Z-x|^2\le C(h|x|^\xi+h^{2/\gamma})$. Consequently
\begin{align}
 \E(Y-x)&=v h^{1/\gamma}e,\label{speed}\\
 \E|Y-\E Y|^2&\le Ch|x|^\xi+C_{\rm rule}h^{2/\gamma}.\label{disp}
\end{align}
Only the second constant depends on the rule. For two samples take
the larger projection. The identity $\max(u,w)=(u+w+|u-w|)/2$
gives speed $a=\E|e\cdot Z_{\rm pair}(1)|/2>0$, where $Z_{\rm pair}$
is the ordinary pair difference from coincidence. Positivity follows
from rotation invariance and \eqref{lap}.

\begin{lem}[The critical speed gain]\label{speedgain}
When $\gamma=1$, finite rules have arbitrarily large speeds.
\end{lem}
\begin{proof}
Fix a rule with speed $v\ge0$. First take two ordinary samples at
time $\delta\in(0,1)$. On both branches repeat the rule for $N$ steps
of length $h=(1-\delta)/N$. Take the larger final projection.
If the rule has $L$ leaves, attach a fresh copy at every leaf at each
step, using the same interval kernel for all copies. This gives $2L^N$
leaves. Each choice uses only the current copy, so we can reveal just
the two chosen branches one step at a time.
Write $D_j$ for the difference between branches after $j$ steps.
The new speed is
\begin{equation}\label{gain}
 (1-\delta)v+\tfrac12\E|e\cdot D_N|.
\end{equation}
The common drift cancels from the difference. We show that the
ordinary pair noise survives as $N\to\infty$ for this fixed rule.

At each step add ordinary samples from both current positions.
Their endpoint difference $U$ has the ordinary pair transition from
$D_j$ conditionally on the past. By the extra sample comparison,
$D_{j+1}-U$ has conditional mean zero and conditional second moment
at most $C_{\rm rule}h^2$. We do not assume independence from $U$.

Couple to an ordinary pair difference $X_j$ starting at $X_0=D_0$.
Stop at the first grid index when either difference leaves a fixed
closed annulus around zero. Before stopping, sample the Brownian driver
of the ordinary pair from $D_j$ conditionally on its endpoint $U$.
This conditional distribution exists by disintegration on continuous
path space, with the start included as a parameter. Integrating over
$U$ gives Wiener measure conditionally on the past. Use the same
Brownian segment to drive the pair from $X_j$. After stopping use
fresh segments to continue $X$. Both ordinary equations use the
coefficient $(2D)^{1/2}$, smooth away from zero. Noncollision and
nonexplosion give strong solutions from these starts.

For starts $z,w$ in the annulus the two ordinary increments under
this coupling differ in mean square by at most
\[
 Ch|z-w|^2+Ch^2.
\]
Indeed, stop both paths when either leaves a larger annulus with
positive buffer. It\^o isometry and the Lipschitz bound there give
an expected squared stopped separation at time $t$ of at most
$e^{Ct}|z-w|^2$ by Gronwall. Integrate the coefficient difference
once more to bound the stopped increment difference. The probability
of exit by $h$ is $O(h^4)$ by the eighth moment maximal inequality
for the stopped martingales with bounded bracket rates. Linear growth,
the martingale maximal inequality and Gronwall bound fourth moments
of the full paths uniformly up to time one. Cauchy--Schwarz therefore
bounds the contribution on exit by $O(h^2)$.

The stopped grid discrepancy $D_j-X_j$ is a martingale, including
the crossing step. Its expected square $b_j$ satisfies
\[
 b_{j+1}\le(1+Ch)b_j+C_{\rm rule}h^2,\qquad b_0=0,
\]
by splitting the increment at $U$ and bounding the square of a sum.
Iteration and Doob's inequality bound the expected squared maximum
by $O(h)$. The ordinary pair starts at the almost surely nonzero
$D_0$. By continuity and noncollision we can first choose the annulus
so that $X$ stays inside with positive buffer with probability as
close to one as desired. On that event stopping requires a discrepancy
at least the buffer. Thus $D_N$ converges in law to the ordinary
pair difference at time one from coincidence. We never assumed that
selected particles stay apart.

Lower semicontinuity gives $\liminf_N\E|e\cdot D_N|/2\ge a$.
Choose $\delta$ with $\delta v<a/4$, then finite $N$ giving at least
$3a/4$ in the second term of \eqref{gain}. Each iteration raises the
speed by at least $a/2$. The variance constant can grow between
iterations because we choose $N$ anew for each fixed rule.
\end{proof}

\subsection{Absolute continuity in a common environment}
\begin{prop}\label{ac}
For each fixed $x,y$ and $T>0$, the random measures $K_T(x)$ and
$K_T(y)$ are almost surely mutually absolutely continuous.
\end{prop}
\begin{proof}
Let $b=|y-x|>0$. Aim a rule of positive speed $v$ along $(y-x)/b$.
Repeat it for $N$ steps of length $h=(b/(Nv))^\gamma$, taking total
time $t=Nh$. Subtract the linear interpolation of $x,y$ at the grid
times. By \eqref{speed} the result is a martingale. Its expected
squared maximum $M$ satisfies
\[
 M\le Ct(1+|x|^2+b^2+M)+C_{\rm rule}b^2/(Nv^2).
\]
Indeed Doob's inequality bounds $M$ by four times the sum of the
expected conditional variances. Use \eqref{disp} and
$|z|^\xi\le1+|z|^2$ at each starting position $z$.
When $\gamma>1$ fix $v=a$ and let $N$ grow. When $\gamma=1$ use
Lemma~\ref{speedgain} to take speeds tending to infinity. For each
speed choose $N$ large enough that the last term is below $1/v$.
In both cases $t\to0$, so absorption gives $M\to0$.

Append an independent ordinary kernel of duration $T-t$. Given all
kernels, denote the ordinary final laws from $x,y$ by $A,C$ and the
selected final law from $x$ by $B$. The finite leaf bound gives
$B\ll A$. Sample the selected and ordinary intermediate positions from
$x$ and $y$ independently given the prefix. Both converge in probability
to $y$, the latter by stochastic continuity. By convexity,
$\E\|B-C\|_{\TV}$ is at most the expected variation distance of the
two suffix rows at those positions. This tends to zero by independence,
mean variation continuity from \eqref{l2} with tail truncation, and
scaling since $T-t\to T>0$. The distance is bounded by two.

The mass of the part of $C$ singular to $A$ equals
$\lim_{j\to\infty}(C-jA)^+(\R^d)$ by Lebesgue decomposition.
Each positive mass is measurable since the supremum over sets can
use a countable generating algebra by approximation in $C+jA$ measure.
The singular mass is at most $\|B-C\|_{\TV}$ since $B\ll A$.
The joint law of $A,C$ stays fixed under subdivision by \eqref{mom}.
Thus the expected singular mass is zero. Interchange $x,y$ to finish.
\end{proof}

\subsection{Preventing escape to infinity}
Dilation transfers Proposition~\ref{ac} to $Q=Q_1$. For every $R<\infty$,
\[
 a_n(R)=\sup_{|x|,|y|\le R}
 \E\left(\frac{\|Q(x)-Q(y)\|_{\TV}}{2}\right)^n\longrightarrow0
 \quad(n\to\infty).
\]
Indeed the fraction is strictly below one almost surely for each
fixed pair. The expectations are continuous by mean variation
continuity. Monotone convergence to zero is uniform on this compact
set by Dini's theorem.

Fix $0<\eta<1$. Choose an integer $k$ and $q$ with
$e^{-k/\gamma}<q<\eta/2$. For $w(x)=1+|x|^k$ we have
$\E Qw(x)\le qw(x)+C$. In fact before the final dilation in
\eqref{ou}, division by $|x|$ gives a unit start with elapsed time
$(\exp(1)-1)/|x|^\gamma$. As $|x|\to\infty$ the endpoint converges
to the start in probability with uniformly bounded moments of every
order by \eqref{lap} and rotation. The final dilation contributes
$e^{-k/\gamma}$ to the limiting moment ratio. On compact sets use
\eqref{lyap}.

For a zero-mass input $\mu$ set $m=\|\mu\|_{\TV}$ and $l=|\mu|(w)<\infty$.
Use primes for the corresponding quantities after $Q$. Then
\begin{align}
 \E[(m')^n]&\le a_n(R)m^n+\frac{2m^{n-1}l}{1+R^k},\label{con}\\
 \E[(m')^{n-1}l']&\le qm^{n-1}l+Cm^n.\label{con2}
\end{align}
For $m>0$ normalize both Jordan parts by $m/2$ and take their product
coupling. Its mass outside the product ball is at most
$2l/(m(1+R^k))$. Integrate the row difference under this coupling
and use Jensen's inequality for \eqref{con}. For \eqref{con2} use
$m'\le m$ and $|\mu Q|\le|\mu|Q$. Both bounds hold at zero.

Choose $\varepsilon>0$ with $\varepsilon C<\eta/2$, then $R$ with
$2/(1+R^k)<\varepsilon\eta/2$. Finally take $n$ large enough that
$a_n(R)<\eta/2$. Thus $m^n+\varepsilon m^{n-1}l$ contracts in
expectation by a factor at most $\eta$. Iterate independent steps
from a nonzero smooth compact zero-mass density. The $n$th absolute
moment of any bounded test pairing after $j$ steps is at most
$C_n\eta^j$ for a fixed test. For even $n$ choose the test in
\eqref{decay}. Taking $j$th roots at fixed $n$ gives
$e^{-\lambda_n}\le\eta$. Since $\eta$ was arbitrary,
$\zeta_n=\gamma\lambda_n\to\infty$ through even orders.

\subsection{Comparison with the proposed uniform bound}
Take $d=2$, $\xi=1$, $L=1$ and $\chi(z)=\exp(-|z|^2/2)$.
In \cite{PC} this sets the velocity amplitude $D_1$, source covariance
amplitude $F_0$ and forcing length $\ell$ to one. The dissipation length
is $r_d=2\kappa$. In these units the proposed bound in
\cite[proof of Theorem~3(3)]{PC} reads
\[
 S_{2p}(re;1)\ge c_0(2p-1)!!\,(c_1\E\theta^2)^p r^{\alpha_*}.
\]
We test whether positive constants can hold uniformly as $r\to0$
and $r_d/r\to0$, with $\alpha_*$ independent of $p$.
For any finite proposed exponent $A=\alpha_*$ choose
one fixed $p$ with $\zeta_{2p}>A$. Then $S_{2p}(re;1)/r^A\to0$.
The single-point variance tends as $\kappa\downarrow0$ to
$U_0[\chi](0)>0$ by Section~\ref{station}.

The discrepancy persists along an inertial sequence at positive
diffusivity. Set $r_j=2^{-j}$. By fixed-separation convergence choose
$0<\kappa_j<r_j/(2j)$ with variance above half its limit and
\[
 |S_{2p,\kappa_j}(r_j e;1)-S_{2p}(r_j e;1)|<r_j^A/j,
\]
where the extra subscript denotes molecular diffusivity. Thus
$r_d/r_j\to0$ but $S_{2p,\kappa_j}(r_j e;1)/r_j^A\to0$.
This excludes the positive increment lower bound of \cite[Theorem~3(3)]{PC}
if interpreted uniformly in this range for the same stationary law.
It does not test a dissipation tail at fixed diffusivity.

\section{Separation above the threshold}\label{sep}
Let $1<\xi<2$. To keep two clouds apart we need one event that
controls every particle in a finite list, with probability independent
of the length of the list. We first construct this event for smooth
approximations. We then compare each rough path separately with those
approximations on successively shorter intervals.

\begin{lem}[A common short-time estimate]\label{common}
Let $v$ be a smooth compactly supported vector field and $\phi_t$ its
flow. Fix a compact set of starts and $\epsilon>0$. Consider any
finite list of adapted solutions on $[0,1]$ with starts in this set,
driven by the same cylindrical Brownian motion in the Fourier space:
\begin{equation}\label{smallnoise}
 \dd X_t=v(X_t)\dd t+\sqrt\tau\,\sigma(X_t)\dd W_t.
\end{equation}
For all sufficiently small $\tau>0$, with probability at least $1/2$
every solution in the list stays within $\epsilon$ of $\phi_t(X_0)$
throughout the interval. The threshold does not depend on the list.
\end{lem}
\begin{proof}
Choose a ball containing the support of $v$ and all deterministic
paths with margin $2+\epsilon$. Multiply the noise coefficient by a
smooth cutoff equal to one on this ball and zero outside a larger ball.
Call the result $\sigma_*$ and restrict frequencies to $|k|\le1/h$
to obtain $\sigma_h$, $0<h\le1$. In Hilbert--Schmidt norm uniformly
in space,
\begin{equation}\label{freq}
 \|\sigma_*-\sigma_h\|\le Ch^{\xi/2},\quad
 \|\sigma_h\|\le C,\quad
 \|\nabla^j\sigma_h\|\le C_j h^{\xi/2-j}\quad(j\ge1).
\end{equation}
The squared tail costs $C\int_{1/h}^\infty r^{-1-\xi}\dd r$.
For $j$ derivatives the squared cost before differentiating the cutoff
is at most $C_j\int_0^{1/h}r^{2j-1-\xi}\dd r$. The increment variance
bounds the undifferentiated term on the support.

For a dyadic interval $I=[a,a+h]$ let $F_I^l(t,x)$ denote the solution
from $x$ at $a$ with frequency cutoff $1/l$, $t\in I$. Write $N_p$
for the $L^p$ norm of the time supremum, $p\ge2$. We give details of
the differentiability needed below. For fixed $l$ the integral map
on an interval of length $u$ has Lipschitz constant at most
$C_l(u+C_p\sqrt u)$ in $N_p$ by the martingale maximal inequality.
Subdivision gives existence, uniqueness and an $N_p$ bound of
$C_{l,p}|x-y|$ for differences of solutions. The same argument for
linear equations bounds the solution by a constant times the initial
norm and the norms of the integrated forcing terms.

For each coefficient $f$ use $Df(F)J$ and
$Df(F)H+D^2f(F)[J,J]$ as the coefficients of the two variation
equations, with initial values identity and zero. Here $F=F_I^l$.
The linear estimate bounds $N_p(J)$ and $N_p(H)$ using $N_{2p}$ for
products. Subtraction at two starts gives the same Lipschitz estimate
as for $F$, using bounded third derivatives and H\"older with $3p$ for
triple products. For increment $u$ of the start, Taylor's formula gives
$N_p(\Delta F-Ju)\le C_{l,p}|u|^2$. The forcing for the remainder
$\Delta J-H[u,\cdot]$ is bounded by a constant times
\[
 (|\Delta F|^2+|\Delta F-Ju|)|J|+|\Delta F|\,|\Delta J|.
\]
It gives the same quadratic estimate. Thus the derivatives exist in
the space with norm $N_p$. Kolmogorov's criterion with $p>d$ gives
versions continuous in the start in path norm. Integrate the derivative
identities along coordinate segments with rational endpoints, first in
$N_p$. Continuity extends them simultaneously to all coordinate segments,
giving pathwise $C^2$ maps.

For a bounded start measurable at the initial time, first substitute
a simple random variable. Independence of future increments gives the
same difference estimate in $N_2$ with the $L^2$ distance of the starts.
Approximation and pathwise continuity identify the limit with evaluation
of the map. The It\^o isometry passes the equation to the limit.
Localization removes boundedness. Hence uniqueness gives composition
at a fixed cutoff, first for rational starts and then for all starts
by continuity. Only countably many intervals and cutoffs occur.

\smallskip\noindent\textit{Uniform estimates.}
Set $b=(\xi-1)/2>0$ and assume $\tau\le1$. On $I$ put
$D_I=F_I^h-F_I^{h/2}$ and $G_I=\nabla(F_I^h-\phi_{t-a})$.
Uniformly in $x$ we have
\begin{align}
 N_p(D_I)&\le C_p\sqrt\tau\,h^{1+b},\label{fd}\\
 N_p(G_I)+N_p(\nabla D_I)&\le C_p\sqrt\tau\,h^b,\label{fd1}\\
 N_p(\nabla G_I)&\le C_p\sqrt\tau\,h^{b-1}.\label{fd2}
\end{align}
Indeed rescale $I$ to unit length. Drift derivatives cost $O(h)$.
By \eqref{freq} the noise and its first two derivatives cost
$C\sqrt\tau$ times $h^{1/2},h^b,h^{b-1}$ respectively for either
cutoff. Thus the linear estimate uses a subdivision independent of
$h$. The noise difference at a common point costs $C\sqrt\tau h^{1+b}$,
giving \eqref{fd}. Comparison with the deterministic path costs
$C_p\sqrt{\tau h}$. The first variation has bounded moments. Its
difference from the deterministic derivative has drift forcing bounded
by $Ch$ times the position error and noise forcing bounded in $N_p$
by $C_p\sqrt\tau h^b$. This proves \eqref{fd1} by subtraction.
For the second variation the additional drift terms cost $Ch$ times
the position and first variation errors in $N_{2p}$, up to a constant
from bounded moments. The noise terms apart from the linear term cost
at most $C\sqrt\tau h^{b-1}(1+|J|^2)$. This proves \eqref{fd2}.

For $p>d$ the spatial supremum of a smooth function $u$ is bounded by
$C_p h^{-d/p}(\|u\|_p+h\|\nabla u\|_p)$ in spatial norms.
Indeed average the segment formula from $x$ to points in $B_h(x)$.
The gradient term is bounded by $C\int_{B_h(x)}|x-y|^{1-d}|\nabla u(y)|\dd y$,
so H\"older gives the estimate. Apply it at each time and integrate
the pointwise time suprema over the fixed support. Outside the larger
ball both maps are the identity. Put $\delta=b/2$ and take $p\delta>d+1$.
With probability at least $1/2$, simultaneously for all dyadic $I$,
\begin{align}
 \sup_{t,x}|D_I|&\le A\sqrt\tau\,h^{1+\delta},\label{evt1}\\
 \sup_{t,x}\|\nabla F_I^h\|&\le e^{Ch}+A\sqrt\tau\,h^\delta,\label{evt2}\\
 \sup_{t,x}|F_{[0,1]}^1(t,x)-\phi_t(x)|&\le A\sqrt\tau.\label{evt3}
\end{align}
Indeed the failure probability is bounded by
$C_p A^{-p}(1+\sum_{j\ge0}2^{-j(p\delta-d-1)})$ using Markov's
inequality and the $2^j$ intervals at level $j$. Use radius one for
the last estimate. Choose $A$ once.

\smallskip\noindent\textit{Comparison with the rough paths.}
Stop a solution at its first exit from the inner ball. For each $I$
starting before exit let $E_I$ be the supremum up to exit in $I$ of
$|X_t-F_I^h(t,X_a)|$. Put $E_I=0$ otherwise. Then
\begin{equation}\label{leaf}
 \E E_I\le C\sqrt\tau\,h^{1+b}.
\end{equation}
Indeed stop both paths at the same time. Insert the truncated coefficient
at the rough position. Before exit the resulting tail costs
$C\sqrt\tau h^{1+b}$ on rescaled time, and the remaining noise
difference has Lipschitz constant $C\sqrt\tau h^b$. Apply the linear
estimate without conditioning on \eqref{evt1}--\eqref{evt3}.

On that common event, composition at cutoff $h/2$ gives for the left
and right children $I_1,I_2$
\[
 E_I\le A\sqrt\tau h^{1+\delta}
 +\exp(Ch+A\sqrt\tau h^\delta)(E_{I_1}+E_{I_2}).
\]
Only the right map propagates a midpoint error. Exit before the midpoint
uses only the left error. The product of factors along any branch is
at most $K=\exp(2C+A/(1-2^{-\delta}))$. At depth $j$ the sum of
the errors has expectation at most $C\sqrt\tau\,2^{-jb}$ by \eqref{leaf}.
Summability gives convergence to zero almost surely for each path,
hence simultaneously for any given finite list. Iteration and
\eqref{evt3} now bound the distance from each deterministic path by
\[
 A\sqrt\tau\left(1+\frac{K}{1-2^{-\delta}}\right).
\]
Choose $\tau$ small enough to make this less than $\epsilon$.
Continuity excludes exit. The only event of probability less than one
that we needed was common to all starts.
\end{proof}

\subsection{Returning two clouds to disjoint balls}
\begin{prop}\label{trap}
Put $s=\gamma\log 2$. There are two disjoint closed balls $B_+,B_-$
and $q>0$ such that for every pair of probability measures $\mu_\pm$
supported on their respective balls,
\begin{equation}\label{uniformp}
 \mathbb P\{(\mu_+Q_s)(B_+)=(\mu_-Q_s)(B_-)=1\}\ge q.
\end{equation}
\end{prop}
\begin{proof}
Take balls of radius $R/10$ centered at $\pm Re$ for a unit vector $e$.
By \eqref{ou} the motion runs for $2^\gamma-1$ before halving. Divide
space by $R$ and normalize time to one. The covariance multiplier is
$\tau=(2^\gamma-1)/R^\gamma$.

We first realize a finite list of distinct nonzero starts with common
noise. Write $X$ for the stacked driftless motion, $S$ for its stacked
Fourier coefficient including $\sqrt\tau$, and $A=SS^*$. By \eqref{ell}
and noncollision, $A$ stays invertible almost surely. Adjoin an independent
cylindrical Brownian motion $B$ and set $P=S^*A^{-1}S$. For each noise
vector $u$ define
\[
 \dd W(u)=\ip{A^{-1}Su}{\dd X}+\ip{(I-P)u}{\dd B}.
\]
Localize first away from collisions and infinity. Since $P$ is an
orthogonal projection, the bracket rates sum to $\|u\|^2$ and the
cross variation vanishes. Thus the integrals extend without stopping.
The bounded martingale $\exp(iW_t(u)+t\|u\|^2/2)$ on each finite
interval gives the conditional Gaussian increment law by linearity.
Hence $W$ is cylindrical Brownian motion. We have $S\dd W=\dd X$
since $S(I-P)=0$ and $SS^*A^{-1}=I$. Substitution holds first for
simple predictable integrands and then by the bracket isometry after
localizing $S$.

Use tubes of radius $1/8$ about $[e,2e]$ and its reflection. For
$a=e,-e$ multiply $(a_j x_k-a_k x_j)/(d-1)$ by a smooth cutoff equal
to one near the corresponding tube. Choose disjoint supports away
from zero. Differentiate in $k$ and sum over $k$ and the two tubes.
Antisymmetry gives a compact divergence-free field $v$ equal to the
assigned translation $a$ on each tube. As in Section~\ref{tilt} take
$\sigma h=v$ with $E=\|h\|^2<\infty$.

Choose $R$ large enough for Lemma~\ref{common} with $\epsilon=1/20$
and the two normalized starting balls. Under the density
\[
 Z=\exp\big(W_1(h)/\sqrt\tau-E/(2\tau)\big)
\]
the noise centered by $th/\sqrt\tau$ is cylindrical Brownian motion
by completing squares in the conditional increment laws. Thus the
same motion now satisfies \eqref{smallnoise}. Each deterministic path
stays in its tube. After halving, the normalized distance from the
assigned center is at most $(1/10+1/20)/2<1/10$ on the common event.
The tilted probability of simultaneous return is at least $1/2$.
Since $\E Z^2=\exp(E/\tau)$, Cauchy--Schwarz gives original probability
at least $q=\exp(-E/\tau)/4$, independent of list length. Continuity
of the transition and the closed-set inequality extend this lower bound
to repeated starts.

Integrate the list estimate over $m$ independent samples from each
input measure. With $A_\pm=(\mu_\pm Q_s)(B_\pm)$ the product identity
gives $\E(A_+A_-)^m\ge q$. Let $m\to\infty$ by dominated convergence
to get \eqref{uniformp}. The event need not be the same for every
input pair.
\end{proof}

Apply independent steps, conditioning each time on the current pair
of measures. The probability of $j$ consecutive returns is at least
$q^j$. Choose a smooth compact test equal to one on $B_+$ and zero
on $B_-$. On these returns its pairing with the transported difference
is exactly one. Thus its $n$th absolute moment is at least $q^j$.
Apply \eqref{decay} at time $js$ with $\mu=\mu_+-\mu_-$ and take
$j$th roots at each fixed even $n$. This gives
\[
 \lambda_n\le\frac{-\log q}{s}=\frac{\log 4+E/\tau}{\gamma\log 2}.
\]
All constants on the right were fixed before choosing $n$. Since
$\zeta_n=\gamma\lambda_n$ and the exponents increase strictly, this
proves the bounded branch of \eqref{transition} and completes the
proof of Theorem~\ref{main}.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs, and the
text. The author accepts full responsibility for all mathematical claims
and proofs.

\end{document}